\documentclass[11pt,twoside]{article}
\newcommand{\AuthorNames}{Caihua Luo and Yilin Zeng}
\newcommand{\AuthorAddress}{}
\newcommand{\AuthorEmail}{}
\newcommand{\AuthorFunding}{}
\newcommand{\AuthorInterests}{}
\newcommand{\AuthorRights}{}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[paper=a4paper,textwidth=149mm,textheight=227mm,headheight=15pt,
  headsep=6mm,footskip=11mm,centering]{geometry}
\usepackage{microtype,fancyhdr,enumitem,needspace}
\usepackage{etoolbox}
\pretocmd{\subsection}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\section}{\Needspace{11\baselineskip}}{}{}
\usepackage[bookmarksnumbered,hidelinks]{hyperref}
\hypersetup{pdfauthor={\AuthorNames},pdftitle={Projectivity and full theta lifting for type I dual pairs}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt,topsep=4pt}
\newcommand{\prelim}{\Needspace{5\baselineskip}}

\newcommand{\nd}{\mathrm{nd}}

\newcommand{\len}{\operatorname{length}}
\newcommand{\st}{\operatorname{Stab}}

\newcommand{\wh}{\widehat}

\newcommand{\fl}{\mathrm{fl}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Hyp}{\mathbb H}
\newcommand{\Ogp}{\mathrm O}

\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Mp}{\mathrm{Mp}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\hd}{\operatorname{hd}}
\newcommand{\soc}{\operatorname{soc}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\scusp}{\operatorname{sc}}
\newcommand{\wi}{\operatorname{wi}}
\newcommand{\Isom}{\operatorname{Isom}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\an}{\mathrm{an}}
\newcommand{\lin}{\mathrm{lin}}
\newcommand{\cind}{\mathrm{c\text{-}Ind}}
\newcommand{\one}{\mathbf 1}
\newcommand{\T}{\mathcal T}
\newcommand{\F}{\mathcal F}
\newcommand{\R}{\mathcal R}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\Sch}{\mathcal S}
\newcommand{\Heis}{\mathscr H}
\newcommand{\cc}{\mathfrak c}
\newcommand{\eps}{\epsilon}
\newcommand{\bo}{\boxtimes}
\newcommand{\rt}{\rtimes}
\newcommand{\into}{\lhook\joinrel\longrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\rankZ}{\rk_Z}
\newcommand{\Wzero}{W_{\an}}
\newcommand{\Om}{\Omega}

\newcommand{\Lft}{\mathcal L}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\sgnV}{\epsilon_V}
\newcommand{\dlt}{\Delta}
\newcommand{\GLD}[1]{\mathrm{GL}_{#1}(\dlt)}
\newcommand{\Jac}{R_{\mathrm{min}}}

\newcommand{\vol}{\operatorname{vol}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\trd}{\operatorname{Trd}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\parhead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries Projectivity and full theta lifting\\[3pt] for type I dual pairs\par}
\ifx\AuthorNames\empty\else\medskip{\scshape\AuthorNames\par}\fi
\ifx\AuthorAddress\empty\else\smallskip{\small\itshape\AuthorAddress\par}\fi
\ifx\AuthorEmail\empty\else{\small\ttfamily\AuthorEmail\par}\fi
\end{center}
\begin{abstract}
For a type I dual pair over a $p$-adic field of characteristic zero,
let $d$ be the source dimension and $r$ the target Witt index.
For a noncompact source the oscillator representation is projective
exactly when $r\ge d-1$. Full theta lifting is faithful exactly when
$r\ge d$. For non-quaternionic pairs with $r\ge d$ we prove full
faithfulness, compute morphisms between full lifts and characterise
irreducibility by Jacquet modules.
\end{abstract}
\noindent{\small\textit{Keywords.} Theta correspondence, oscillator representation,
projective dimension, Jacquet modules, Fourier rank, branching laws.\par}
\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 22E50. Secondary 11F27, 18G10.\par}

\section{Introduction}\label{s:intro}
Let $F$ be a finite extension of $\mathbb Q_p$. Let $\dlt$ be $F$,
a quadratic extension of $F$, or the quaternion division algebra over
$F$, with its standard involution. Fix a right $\sgnV$-Hermitian
space $V$ and a left $(-\sgnV)$-Hermitian space $W$ over $\dlt$,
both nondegenerate. Write
\[
 (G,H)=(G(V),H(W)),\qquad
 (d,m)=(\dim_{\dlt}V,\dim_{\dlt}W),
\]
\[
 (w,r)=(\wi(V),\wi(W)),\qquad a=d-2w .
\]
Here $\wi$ is the Witt index. Take full orthogonal groups and cover
a symplectic member when its orthogonal partner has odd dimension.
Fix a nontrivial additive character $\psi$ of $F$ and compatible
unitary splitting data for $\omega=\omega_{V,W}$ as in
\cite{AG,GSQ,KuSpl}.

There are two distinct thresholds. Exactness depends on positive
homology, while faithfulness is detected by a single Fourier
coefficient. Above both thresholds we ask which constituents of a
full lift retain the rank of that coefficient.

\subsection{Two thresholds}
Let $\R(G)$ denote the smooth complex category, with the genuine
central sign on a cover, and $\R_{\fl}(G)$ its finite-length subcategory.
For $M\in\R(G)$, $\pi\in\Irr G$, put
\begin{align}
 \Lft_i M&=H_i(G,\omega\otimes M),&
 \T M&=\Lft_0 M=(\omega\otimes M)_G,\label{functor}\\
 \Theta(\pi)&=\T(\pi^\vee),&
 \theta(\pi)&=\hd\Theta(\pi),\qquad p(V,W)=\pd_G\omega .\nonumber
\end{align}
The action in homology is diagonal. The symbols $\vee,\hd,\soc$
denote smooth dual, maximal semisimple quotient and socle, respectively.
We use finite length \cite{Ku,MVW} and Howe duality
\cite{GSQ,GT,Wald} in the form
\[
 \Theta(\pi)\in\R_{\fl}(H),\qquad \theta(\pi)\in\Irr H\cup\{0\}.
\]

\prelim
\begin{thm}[Projectivity and faithfulness]\label{threshold}
For all type I pairs, including quaternionic pairs,
\begin{align}
 p(V,W)=0&\iff\T\text{ is exact}
                   \iff w=0\ \text{or}\ r\ge d-1,\label{threx}\\
 \T\text{ is faithful}&\iff r\ge d.\label{thrfaith}
\end{align}
For non-quaternionic pairs, faithfulness is equivalent to full faithfulness.
\end{thm}

For $w>0$, exactness without faithfulness occurs precisely at $r=d-1$.
Write $\Hyp$ for a hyperbolic plane.

\subsection{Positive degrees}
Fix $W=Y\oplus\Wzero\oplus Y^*$, $\dim_{\dlt}Y=r$. Let $Z$ be the
additive block $Y^*\to Y$ in the radical of $\st_H(Y)$. The
characters $\psi_T$ correspond to forms of the type of $V$
as in \S\ref{s:geom}. Put
\[
 S_T=S_{Z,\psi_T},\qquad
 \rankZ S=\max\{\rk T:S_T\ne0\},\qquad\max\varnothing=-\infty .
\]
For $x\in\mathbb R$ set $x_+=\max(x,0)$ and
\[
 L=\min\{w,(w+a-r)_+\},\qquad U=\min\{w,\lfloor(d-r)_+/2\rfloor\}.
\]

\prelim
\begin{thm}[Derived lifts]\label{bounds}
For $i>0$ and $\Lft_i M\ne0$,
\begin{equation}\label{rineq}
       \rankZ\Lft_i M\ge\max\{r-w+i,\ 2r-d+2i\}.
\end{equation}
Moreover
\begin{equation}\label{pdineq}
 \max\{L,\one_{\{w>0,\ r\le d-2\}}\}\le p(V,W)\le U .
\end{equation}
In particular
\[
 p(V,W)=
 \begin{cases}
 w & r\le a,\\
 (w-1)_+ & r=a+1,\\
 1 & w>0,\ d-r\in\{2,3\}.
 \end{cases}
\]

\end{thm}

\parhead{Equal split ranks}
Adams, Prasad and Savin \cite[Question~6.3]{APS} ask whether $w\le r$
implies projectivity. Theorem~\ref{bounds} gives
\[
 (G,H)=(\Ogp(\Hyp^2),\Sp_4),\qquad
 w=r=2,\quad d-r=2,\quad p(V,W)=1 .
\]
By \eqref{simpleext}, $\Ext^1_G(\omega,\pi)\ne0$ for some simple $\pi$.
This leaves open their question for tempered $\pi$.

For an orthogonal source and $i\ge2$ the second term in
\eqref{rineq} can be increased by
$\min\{2,(w+i-d+r)_+\}$ (Theorem~\ref{refined}).
Corollary~\ref{improve} determines when these bounds fix $p(V,W)$.
The refinement uses the following restriction theorem.

\prelim
\begin{thm}[Orthogonal restriction]\label{branch}
Let $A=C\perp D$ be quadratic, $J=\SO(C)$,
$h=\wi(C)\ge2$, $a_C=\dim C-2h$ and $M\in\R(\SO(A))$.
\begin{enumerate}
\item\label{split} Suppose $C\simeq\Hyp^h$, $D$ is isotropic and $M$ has no nonzero
finite-dimensional submodule. If $M$ is admissible or $\dim D>2$, then
\[
 H_h(J,M|_J\otimes B)=0\qquad(B\in\R(J)).
\]
In particular $\Ext_J^h(M|_J,X)=0$ for admissible $X$.
No simple $J$-module with nonzero Borel Jacquet module embeds in $M|_J$.
\item\label{general} For arbitrary smooth $M$,
\begin{equation}\label{trivial}
 \wi(A)-h>2a_C\quad\Longrightarrow\quad H_h(J,M|_J)=0 .
\end{equation}
The implication also holds for full orthogonal groups.
\end{enumerate}
\end{thm}

\subsection{Full lifts in the stable range}
For the remaining results in the introduction assume
\begin{equation}\label{range}
             \dlt=E\text{ is a field},\qquad r\ge d .
\end{equation}
Write $c$ for its involution and $\eps=\sgnV$ for $E=F$,
$\eps=0$ otherwise. The conventions include
$(\Sp_d,\Ogp_{2d}^{\mathrm{split}})$.
\prelim
\begin{thm}[The full lifting functor]\label{main}
The functor $\T:\R(G)\to\R(H)$ is exact and fully faithful.
There is an exact
$\F:\R(H)\to\R(G)$ such that
\begin{equation}\label{detection}
  \F\T\simeq\id,\qquad 0\ne S\subseteq\T M\ \Longrightarrow\ \rankZ S=d .
\end{equation}
For every subquotient $A$ of $\T M$ and $N\in\R(G)$, recovery induces
\begin{equation}\label{subhom}
 \Hom_H(A,\T N)\xrightarrow{\ \sim\ }\Hom_G(\F A,N).
\end{equation}
For $i\geq0$ the natural map
$\Ext_G^i(M,N)\to\Ext_H^i(\T M,\T N)$ is split injective.
\end{thm}

\prelim
\begin{cor}[Simple submodules]\label{soc}
For every smooth $M$, the simple submodules of $\T M$ and $M$
are in bijection
\[
           S\longmapsto\F S,\qquad U\longmapsto\soc\T U .
\]
For $\pi\in\Irr G$ the full lift is nonzero.
Its socle $L$ is simple and is its unique rank-$d$ constituent.
Moreover
\begin{equation}\label{equiv}
 [\Theta(\pi):L]=1,\qquad
 \Theta(\pi)=\theta(\pi)\quad\Longleftrightarrow\quad\rankZ\theta(\pi)=d.
\end{equation}
\end{cor}

\subsection{Two Jacquet module tests}
For $0\leq k\leq w$ write
\begin{align*}
 V&=X_k\oplus V_k\oplus X_k^*,& \dim_E X_k&=k,& P_k&=\st_G(X_k),\\
 G_k&=G(V_k),& V_k&\simeq V\ominus\Hyp^k,&
 \T_k N&=(\omega_{V_k,W}\otimes N)_{G_k}.
\end{align*}
Use normalised induction $i_P$
and Jacquet functors $R_P$. On $\GL_k=\GL_k(E)$ write $\nu=|\det|_E$.
The source and target splitting factors are $c_W,c_V$, respectively
(\S\ref{s:models}). For a character $\chi$ of $J$ put
$A_{J,\chi}=A/\langle ja-\chi(j)a\rangle$.

Set $\D_0 M=M$. For $1\leq k\leq w$ let
\begin{align}
 b&=\frac{m-d+1+\eps}{2},&
 \alpha_k&=b+\frac{k-1}{2},\label{b}\\
 U_k(M)&=(c_W\bo\one)\otimes R_{P_k}M,&
 \D_k M&=U_k(M)_{\GL_k,\nu^{-\alpha_k}} .\label{der}
\end{align}

\prelim
\begin{thm}[Morphisms between full lifts]\label{homiso}
Under \eqref{range}, for $0\le k\le w$ there is a natural isomorphism
\begin{equation}\label{cross}
 \Hom_{G_k}(\D_k M,N)\xrightarrow{\ \sim\ }\Hom_H(\T M,\T_k N)
 \qquad(M\in\R(G),\ N\in\R(G_k)).
\end{equation}
For $k=0$ this is full faithfulness. For $k>0$ it sends
$q$ to $\T_k(q)\mathcal J_M$, with $\mathcal J_M$ given by
\eqref{integral} for fixed measures and model identifications.
Its inverse is \eqref{inverse}.
Neither input is required to have finite length. For
$I(q)=\T_k(q)\mathcal J_M$ and $B=\im q$, one has
\begin{equation}\label{imageformula}
 \soc\im I(q)=\soc\T_k B,\qquad
 \rankZ\big(\T_k B/\im I(q)\big)<d-2k .
\end{equation}
For $k=0$ put $\mathcal J_M=\id_{\T M}$.
\end{thm}

The quotient version of \eqref{cross} is Proposition~\ref{descend}.
For $\T M\onto X$, the source of the corresponding $G_k$-map is
the coefficient $\mathcal C_k X$ of \eqref{multiplicity}. In particular,
$\mathcal C_k\T M\simeq\D_k M$.

For $M$ of finite length define
\begin{equation}\label{supports}
 \begin{aligned}
 B_k&=\scusp(\nu^{-\alpha_k}|_{\GL_k})
       =\{\nu^{-b-i}:0\leq i<k\},\\
 \scusp_k(M)&=\{\,\scusp(\tau):[U_k(M):\tau\bo N]>0
                             \text{ for some }N\in\Irr G_k\,\}.
 \end{aligned}
\end{equation}
The cuspidal support $\scusp(\tau)$ is an unordered multiset.

\prelim
\begin{thm}[Rank and irreducibility]\label{test}
Let $\pi\in\Irr G$, $M=\pi^\vee$ and
$t=\max\{0\leq k\leq w:\D_k M\ne0\}$. Then
\begin{align}
 \rankZ\theta(\pi)&=d-2t,\label{rankformula}\\
 \Theta(\pi)=\theta(\pi)
 &\quad\Longleftrightarrow\quad
      B_k\notin\scusp_k(M)\quad\text{for all }1\leq k\leq w.\label{criterion}
\end{align}
The head $N_t=\hd\D_t M$ is simple, with
$\theta(\pi)\simeq\soc\T_t N_t$.
If $S$ is a constituent of $\Theta(\pi)$ of rank $e<d$, then
\[
 \begin{gathered}
 e=d-2k,\quad 1\leq k\leq w,\quad B_k\in\scusp_k(M),\\
 S_T\ne0,\ \rk T=e\quad\Longrightarrow\quad T_{\nd}\simeq V_k ,
 \end{gathered}
\]
where $T_{\nd}$ is the nonsingular quotient.
\end{thm}

For general $0\ne M\in\R_{\fl}(G)$, define $t$ by the same maximum.
Write $L_{[e]}$ for the sum of the simple summands of Fourier rank
$e$ in a semisimple $H$-module $L$. The least rank in $\hd\T M$ is
$e=d-2t$, and Proposition~\ref{last} gives
\begin{equation}\label{introhead}
       (\hd\T M)_{[e]}\simeq\soc\T_t(\hd\D_t M).
\end{equation}

For $M=\pi^\vee$ and $k>0$ the two tests satisfy
\[
 \D_k M\ne0\ \Longrightarrow\ B_k\in\scusp_k(M)
   \ \Longrightarrow\ \D_j M\ne0\text{ for some }1\leq j\leq k .
\]
The second implication holds for all finite-length $M$
(Lemma~\ref{prefix}). Example~\ref{ex:two}
has $k=2$ and $j=1$ with $\D_2 M=0$.

\subsection{Length by rank}
For a finite-length $H$-module $X$, let $\mu_e(X)$ count its
rank-$e$ factors with multiplicity. For $M\in\R_{\fl}(G)$ put
\[
 m_k(M)=\mu_{d-2k}(\T M)\quad(0\le k\le w).
\]
For $0\le k\le w$ and $N\in\Irr G_k$, Corollary~\ref{soc} for $V_k$
gives a simple module $\Sigma_k(N)=\soc\T_k N$ of rank $d-2k$.
For $k>0$ put
\[
 \xi_k=\nu^{-\alpha_k}|_{\GL_k},\qquad
 c_k(M)=\sum_{N\in\Irr G_k}[U_k(M):\xi_k\bo N].
\]

\prelim
\begin{thm}[Length by rank]\label{lengthbound}
Let $M$ have finite length. Then $m_0(M)=\len M$ and
\begin{equation}\label{ranklength}
 \len\D_k M\ \le\ m_k(M)\ \le\ c_k(M)
                       \qquad(1\le k\le w).
\end{equation}
For $1\le k\le w$ and $N\in\Irr G_k$ one has
\begin{equation}\label{individual}
 [\D_k M:N]\ \le\ [\T M:\Sigma_k(N)]\
                \le\ [U_k(M):\xi_k\bo N].
\end{equation}
In particular
\[
 \len M+\sum_{k=1}^w\len\D_k M\ \le\
 \len\T M\ \le\ \len M+\sum_{k=1}^w c_k(M).
\]
\end{thm}

The lower bound counts the rank-$d-2k$ factors in the image of
$\mathcal J_M$. If $\sum_{k>0}c_k(M)=1$, this gives a nonsplit
sequence even for reducible $M$ (Corollary~\ref{oneextra}). The upper bound counts characters in an exact
localised coefficient. Equations \eqref{kernelcounts} and
\eqref{defect} give the respective equality criteria.

The three tests use different information about $U_k(M)$.
\[
\begin{array}{c|l}
 \text{datum}&\text{conclusion}\\ \hline
 B_k\in\scusp_k(M)&\D_jM\ne0\text{ for some }1\le j\le k\\
 c_k(M)&\text{upper bound at rank }d-2k\\
 \D_k M&\text{lower bound and maps to lifts from }V_k
\end{array}
\]
For $\Sp_4$ with a split orthogonal target, Examples~\ref{ex:one}
and \ref{ex:two} separate the tests. Proposition~\ref{fourlengths}
gives the four lengths. In \eqref{fourmap} a nonzero
$\mathcal J_M$ has proper image.

\subsection{From Howe duality to full lifts}\label{s:history}
\parhead{The irreducible quotient}
Weil constructed the representation underlying the correspondence
\cite{Weil}. Howe formulated the duality problem for its restriction
to a dual pair \cite{Howe}. In the non-Archimedean theory, Kudla
\cite{Ku} and M\oe glin, Vign\'eras and Waldspurger \cite{MVW}
established the basic properties of the full lift. For a supercuspidal
input a nonzero full lift is already irreducible. For general inputs
the distinction between the two modules in
\[
              \Theta(\pi)\onto\theta(\pi)
\]
is essential. Waldspurger \cite{Wald} proved duality for odd residual
characteristic in the non-quaternionic setting. Li, Sun and Tian
\cite{LST} proved multiplicity freeness of the semisimple quotient.
Gan and Takeda \cite{GT} proved duality for non-quaternionic pairs
without a restriction on the residual characteristic. Gan and Sun
\cite{GSQ} treated the quaternionic case. These results identify the
head. They leave open the structure of the kernel of the displayed map.

\parhead{First occurrence and Fourier rank}
Kudla's filtration \cite{Ku} relates Jacquet modules in successive
members of a Witt tower. The splittings in \cite{KuSpl} fix the
characters in these comparisons. Kudla and Rallis \cite{KR} studied
the relation between first occurrences in two towers. Sun and Zhu
\cite{SZ} proved the conservation relations. Atobe and Gan \cite{AG}
determined first occurrences and lifts of tempered representations
in terms of parameters in the cases treated there.
In \S\ref{s:first} we use conservation to produce inputs with
prescribed first occurrence. Varying the input is crucial for the
lower bound on $\pd_G\omega$.

Howe's rank for unitary representations \cite{HoweRank} and Li's work
on singular and low-rank representations \cite{Li,LiSing} relate
small Fourier support to theta lifting. G\'omez and Zhu \cite{GZ}
studied the transfer of generalised Whittaker models. Here we use
the characters of a single abelian subgroup $Z$. For a nonzero
finite-length input, \eqref{introhead} identifies the entire summand
of least rank in the head, including its multiplicities.

\parhead{Projectivity}
Adams, Prasad and Savin \cite{APS} studied the Euler--Poincar\'e
characteristic of the oscillator representation. Their question
about projectivity concerns the individual higher Ext groups.
For the type II pair $(\GL_n,\GL_m)$, M\'inguez \cite{Ming}
described the correspondence explicitly. Xue \cite{Xue} determined
all full lifts for $\GL_2\times\GL_2$ and the tempered case for
$\GL_n\times\GL_{n+1}$. Chen, Li, Long, Tang and
Zou \cite[Theorem~1.10]{CLLTZ} obtained the projectivity criterion
$m\ge2n-1$ over $\GL_n$. Wu \cite{Wu} proved that a nonzero small lift
occurs with Jordan--H\"older multiplicity one in the full lift.
For type I pairs the corresponding projectivity threshold for a
noncompact source is $r=d-1$. The next index $r=d$ is the first
at which a coefficient of rank $d$ can recover the input.
For real groups, compare Lang \cite{SJL} on projectivity and
Loke and Ma \cite[Theorem~A]{LM} on invariants of lifts.

The restriction problem in Theorem~\ref{branch} belongs to the
homological study of branching laws \cite{DP23}. We use the building
resolution of Schneider and Stuhler \cite{SS} and its variants for
covers \cite{FP}. For top homology the duality theorem of Nori and
Prasad \cite{NP} allows arbitrary smooth coefficients. It converts
the vanishing question into one about embeddings of the Steinberg
representation.

\parhead{When is the full lift irreducible?}
For symplectic--even orthogonal pairs, Mui\'c \cite{Muic06,Muic08}
studied rank-one reducibility and discrete series. In particular,
for a discrete series input with nonzero tempered small lift,
the full lift is irreducible \cite[Theorem~6.2]{Muic08}.
Hanzer \cite{Han,HanII} proved the discrete series conjecture of
Mui\'c and described the reducible tempered cases, including their
length and constituents.

Chen and Zou \cite[Definition~4.2, Theorems~6.1 and 7.1]{CZ}
give a sufficient condition excluding two factors. Under \eqref{range},
\eqref{criterion} is necessary and sufficient. For symplectic sources
and split orthogonal targets, Lemma~\ref{orderedfactors} gives a
sufficient condition excluding just $\nu^{-b}$.
The unitary corollary \cite[p.~729, Corollary~7.3]{CZ} excludes
the family $(\Sp_d,\Ogp_{2d}^{\rm split})$.
On this family Proposition~\ref{unitary} gives
\[
 \len\Theta(\pi)=1+\one_{\{\pi=\one\}}
 \qquad(d>0,\ \pi\text{ irreducible unitarisable}).
\]
We compare the two sets of hypotheses in \S\ref{s:cz}.

\subsection{Structure of the proofs}
Put $e=\rankZ S$, $n=r-e$. A nonzero layer in Kudla's filtration
satisfies $2j\le d-e$. For $j<n$, the difference between the largest
fixed exponent and the largest permitted one is
\[
       \frac{\ell}{2}(d-e-2j),\qquad
       \ell^2=[\dlt:Z(\dlt)] .
\]
At $2j=d-e$ the nonempty residual Gram fibre is a torsor. Thus
\[
\begin{array}{c|c|c}
 S&\text{index}&\text{remaining calculation}\\ \hline
 \Lft_i M,\ i>0 & j=n & \text{homology on a stabiliser}\\
 \text{subquotient of }\T M,\ e<d,\ \eqref{range}
          &2j=d-e&\text{opposite Jacquet modules}
\end{array}
\]
Section~\ref{s:odd} treats the exceptional one-block case.
Section~\ref{s:first} supplies the lower bounds. The restriction theorem in \S\ref{s:branch}
gives the refinement in \S\ref{s:refine}.

For the second row, Lemma~\ref{opposite} distinguishes submodules
from quotients. The passage from one coefficient to a morphism is
\[
 \F_k\T M\ \onto\ \mathcal C_k\T M\
       \xrightarrow[\ \beta_M\ ]{\ \sim\ }\D_k M\quad(k>0),
\]
where $\F_k$ denotes recovery for $V_k$. Section~\ref{s:eval}
constructs both maps. Injectivity on the kernel of a quotient
then gives Proposition~\ref{descend}. We use it to read off the
least rank in the head. Sections~\ref{s:word} and \ref{s:end}
treat irreducibility and composition multiplicities.

\section{Homology and compact invariants}\label{s:models}
Let $\ell=\sqrt{[\dlt:Z(\dlt)]}$ and $\nu=|\Nrd|_{Z(\dlt)}$,
using the determinant over a field. For a hyperbolic reduction write
$V_j=V\ominus\Hyp^j$, $G_j=G(V_j)$ and $W_j=W\ominus\Hyp^j$.
Write $\varpi$ for a uniformiser of $F$, $\mathfrak o_F$ for its
ring of integers and $v_F(\varpi)=1$.
Put
\[
 \eps=
 \begin{cases}
 \sgnV&\dlt=F,\\
 0&[\dlt:F]=2,\\
 -\sgnV&\dlt\text{ quaternionic}.
 \end{cases}
\]
For $P=LU$ use $R_P A=\delta_P^{-1/2}A_U$. Write $\times$ for
normalised induction on general linear groups and $\rt$ on isometry
groups. For $P_j=\st_G(X_j)$ and $Q_D=\st_H(D)$, where
$X_j\subseteq V$ and $D\subseteq Y$ are isotropic of dimensions $j,n$,
respectively, the moduli and the characters of zero evaluation are
\begin{equation}\label{moduli}
\begin{array}{c|cc}
 &\delta^{1/2}&\text{zero evaluation}\\ \hline
 P_j &\nu^{(\ell(d-j)-\eps)/2} & c_W\nu^{\ell m/2}\\
 Q_D &\nu^{(\ell(m-n)+\eps)/2} & c_V\nu^{\ell d/2}.
\end{array}
\end{equation}
For the splitting characters and the filtration we use
\cite{Ku,KuSpl}, \cite[\S\S2,5]{AG} and \cite[Lemma~4.2]{GSQ}.
In dimension zero we retain the one-dimensional oscillator with its
inherited action. Denote the unique simple object on a zero source by
\begin{equation}\label{zerochar}
 N_{\rm z}=\begin{cases}
      \one & G(0)=1,\\
      \operatorname{sgn}_{\mu_2} & G(0)=\Mp(0)=\mu_2
                              \text{ in a genuine tower}.
     \end{cases}
\end{equation}

\prelim
\begin{lem}[Signs on a covering Levi]\label{levsign}
Suppose $G=\Mp(V)$. Pull the Levi of $P_k$ back along
\[
 \widetilde{\GL}(X_k)\times G_k\longrightarrow L_k,\qquad
 \ker=\Delta\mu_2 .
\]
The two kernel generators of the individual covers act by the signs
\[
\begin{array}{c|cc}
 &(-1,1)&(1,-1)\\ \hline
 R_{P_k}M & -1&-1\\
 c_W\bo\one &-1& 1\\
 U_k(M)&1&-1 .
\end{array}
\]
Thus $U_k(M)$ is a module for $\GL(X_k)\times G_k$, genuine on
$G_k$. The same rule holds on the target with $c_V^{-1}$.
For an ordered decomposition of $X_k$, lifts of distinct blocks
commute and the pullback of $c_W$ is the product of its restrictions.
\end{lem}
\begin{proof}
Use the Levi description in \cite[\S\S2.3--2.5]{GS} and the zero
orbit in \cite[Lemma~5.1]{AG}. Both generators map to the central
sign of $G$. On the general linear cover the law is
\[
 (a,z)(b,t)=(ab,zt(\det a,\det b)_F).
\]
Symmetry of the Hilbert symbol gives commutation on disjoint blocks.
Apply the genuine character to the product of the lifts.
\end{proof}

\subsection{Homological identities}
Write $*$ for algebraic duality. For unimodular $J$ set
$\Tor_i^J(A,B)=H_i(J,A\otimes B)$.

\prelim
\begin{lem}[Resolutions and duality]\label{ExtTor}
Either variable computes $\Tor^J$. For smooth $A,B$,
\begin{equation}\label{dualall}
 \Tor_i^J(A,B)^*\simeq\Ext^i_J(A,B^\vee).
\end{equation}
If $J'\subseteq J$ is closed and unimodular, then
\begin{equation}\label{shapiro}
 \Tor_i^J(\cind_{J'}^J A,B)\simeq\Tor_i^{J'}(A,B|_{J'}).
\end{equation}
\end{lem}
\begin{proof}
Use \cite[Lemma~3.1(a)]{NP} and Shapiro's lemma
\cite[Proposition~1.15]{BDp}. For the same calculation on a cover
or a disconnected group take $P_K=\cind_K^J\one$, $K$ compact open.
Then
\[
 P_K\otimes B\simeq\cind_K^J(B|_K)\ \text{is projective},\qquad
 ((P_K\otimes B)_J)^*=(B_K)^*=(B^\vee)^K .
\]
Take sums of $P_K$ in both resolutions and project to the prescribed
central signs. The first identity gives balance. The second identifies
the dual complex with the Hom complex, so exactness of algebraic
duality gives \eqref{dualall}.
\end{proof}
In particular $\Lft_i=L_i\T$.

\prelim
\begin{lem}[Integration on a parabolic quotient]\label{quotdensity}
Fix left Haar measures $\dd g,\dd_\ell p$ on $G,P$. For a complex
vector space $A$ set
\[
 \mathscr D_P(A)=\{F\in C^\infty(G,A):F(pg)=\delta_P(p)F(g)\}.
\]
There is a right $G$-invariant integral $I_P:\mathscr D_P(A)\to A$
normalised by
\[
 I_P(A_P f)=\int_G f(g)\dd g,\qquad
 A_P f(g)=\int_P f(pg)\dd_\ell p,\quad f\in C_c^\infty(G,A).
\]
In a local section $s$ of $P\backslash G$, write
$\dd g=\dd_\ell p\,\dd\mu_s(q)$ for $g=p\,s(q)$. Then
\begin{equation}\label{sectionlaw}
 s'=a s\quad\Longrightarrow\quad
 \dd\mu_{s'}=\delta_P(a)^{-1}\dd\mu_s,\qquad
 F(s')\dd\mu_{s'}=F(s)\dd\mu_s .
\end{equation}
\end{lem}
\begin{proof}
For scalars use \cite[proof of Theorem~2.4.2]{Cass}.
With $\dd_\ell p=\delta_P(p)^{-1}\dd_r p$ one has
$\dd_\ell(p a)=\delta_P(a)^{-1}\dd_\ell p$, so
$A_P f(a g)=\delta_P(a)A_P f(g)$. In a chart, left $P$-invariance
gives the stated product measure. Substitution $p=p'a(q)$ gives
\eqref{sectionlaw}. Integrate over a finite disjoint compact open
refinement of the charts. Each $F\circ s$ has finite image there,
so the formula applies to $A$-valued functions as well.
\end{proof}

\prelim
\begin{lem}[Diagonal coinvariants]\label{diagonal}
For smooth modules $B$ of $L$ and $M$ of $G$ with cancelling signs,
\begin{equation}\label{diag}
 \Tor_i^G(i_P^G B,M)\simeq\Tor_i^L(B,R_P M)\qquad(i\ge0).
\end{equation}
\end{lem}
\begin{proof}
In degree zero put $F(g)=[f(g)\otimes\overline{gv}]$ in
$(B\otimes R_P M)_L$. The two half-moduli give
$F(pg)=\delta_P(p)F(g)$. By Lemma~\ref{quotdensity} the map
$[f\otimes v]\mapsto I_P(F)$ has transpose
\[
 \Hom_L(R_P M,B^\vee)\simeq\Hom_G(M,i_P^G B^\vee)
                 \simeq\Hom_G(M,(i_P^G B)^\vee)
\]
by reciprocity and the induced pairing
\cite[\S5.2]{FP}, \cite[Theorem~2.4.2]{Cass}.
The pairing works for arbitrary smooth $B$ since
$|P\backslash G/K|<\infty$ and $(B^\vee)^J=(B^J)^*$ for compact
open $K\subseteq G$, $J\subseteq L$. Resolve $M$ and use that
$R_P$ is exact with exact right adjoint.
\end{proof}

\subsection{Finite generation}
Let $G^+=\SO(V)$ for an orthogonal source and $G^+=G$ otherwise,
retaining the cover. We use the block decomposition, noetherianity and
preservation of finite generation under parabolic induction
\cite[Theorems~7.14--7.16]{FP}.

\prelim
\begin{lem}[Detection by Levi blocks]\label{levi}
For a noncuspidal block $\mathfrak s$ of $G^+$ there are finitely
many pairs $(P,\mathfrak t)$, with $P$ an isotropic $j$-plane
stabiliser, $j>0$, and $\mathfrak t$ a Levi block, such that
\begin{equation}\label{detectlevi}
 A\in\R(G^+)_{\mathfrak s}\text{ is finitely generated}
 \ \Longleftarrow\
 e_{\mathfrak t}R_P A\text{ is finitely generated for every pair}.
\end{equation}
\end{lem}
\begin{proof}
Embed a simple module of the block into a cuspidal induction.
Enlarge the parabolic to a plane stabiliser and apply transitivity
and reciprocity \cite[\S5.2]{FP}. Only finitely many Weyl positions
occur. Include both orbits of maximal planes for even $\SO$ when needed.
Every nonzero module has a simple subquotient, hence
\[
      \bigcap_{(P,\mathfrak t)}\ker(e_{\mathfrak t}R_P)=0
                    \quad\text{on }\R(G^+)_{\mathfrak s}.
\]
Lift generators of the projections to $A$. Exactness annihilates
the quotient by their $G^+$-span.
\end{proof}

\prelim
\begin{lem}[Cuspidal blocks]\label{cuspidal}
For compact open $K\subseteq H$ and cuspidal $\mathfrak s$ with
compact centre of $G^+$, $e_{\mathfrak s}\omega^K$ has finite length.
\end{lem}
\begin{proof}
The unramified twist torus is trivial. The cuspidal generator of
\cite[\S9.1]{FP} gives a semisimple block with finitely many simples.
For each such $\rho$,
\begin{equation}\label{mult}
 \Hom_{G^+}(\omega^K,\rho)
  \simeq\Hom_G(\omega,\operatorname{Ind}_{G^+}^{G}\rho)^K .
\end{equation}
Put $I=\operatorname{Ind}_{G^+}^G\rho$. By finite index, left
exactness and admissibility,
\[
 \dim\Hom_G(\omega,I)^K
 \le\sum_{\pi}[I:\pi]\dim(\Theta(\pi)^\vee)^K<\infty .
\]
Thus \eqref{mult} bounds the multiplicity of each $\rho$.
\end{proof}

\prelim
\begin{lem}[Induction step]\label{step}
Assume blockwise finite generation of the compact open invariants
of the oscillator for smaller source dimension. For $P$ as in
Lemma~\ref{levi}, $e_{\mathfrak t}R_P(\omega^K)$ is finitely generated.
The assertion includes $P=G^+=\GL_1$ for split $\SO_2$ with $j=1$.
\end{lem}
\begin{proof}
For $0\le i\le\min(j,r)$ take an isotropic $i$-plane $Y_i$ in $W$.
Up to twists and induction the data in Kudla's filtration
\cite[Lemma~5.1]{AG}, \cite[Lemma~4.2]{GSQ} are
\[
 \one_{\GLD{j-i}}\bo\Sch(\GLD{i})\bo\omega_{V_j,W_i},
 \qquad \dim V_j=d-2j<d .
\]
For $\SO$ restrict the last action. Put $Q_i=\st_H(Y_i)$.
For each $g\in Q_i\backslash H/K$, choose a compact open product
$K_1\times K_2$ in the Levi image of $Q_i\cap gKg^{-1}$ killing
the twists. Averaging gives a summand of
\[
 \one_{\GLD{j-i}}\bo\cind_{K_1}^{\GLD{i}}\one
       \bo\omega_{V_j,W_i}^{K_2}.
\]
The middle factor is cyclic on $\one_{K_1}$. The last has finite
type in each block by induction. For fixed $\mathfrak t$ only
finitely many blocks occur by Weyl conjugacy. Apply
\cite[Theorem~7.16]{FP} and $|Q_i\backslash H/K|<\infty$.
\end{proof}

\prelim
\begin{lem}[Finite generation in each block]\label{finite}
For $K\subseteq H$ compact open and $\mathfrak s$ a Bernstein block
of $G^+$, the module $e_{\mathfrak s}\omega^K$ is finitely generated
over $G^+$. No relation between $r$ and $d$ is needed.
\end{lem}
\begin{proof}
Induct on $d$, starting at $0$. Use Lemma~\ref{cuspidal} for
cuspidal blocks with compact centre. For a noncuspidal block apply
Lemma~\ref{levi} to $e_{\mathfrak s}\omega^K$. The required projections
are summands of those in Lemma~\ref{step}. For split $\SO_2$,
$R_P=\id$, but $j=1$ and $\dim V_j=d-2=0$. Thus this case
also uses only smaller source dimension.
\end{proof}

\subsection{Detection of projective dimension}
Write $A\mid B$ if $A$ is a direct summand of $B$.

\prelim
\begin{lem}[Compact summands]\label{fingen}
For compact open $K\subseteq H$ and blocks $\mathfrak s$ of $G^+$,
\begin{equation}\label{detectpd}
 p(V,W)=\max_K\pd_G\omega^K
       =\max_{K,\mathfrak s}\pd_{G^+}e_{\mathfrak s}\omega^K\le w .
\end{equation}
Zero summands are omitted.
\end{lem}
\begin{proof}
Apply the compact decomposition of \cite[Lemmas~2.1--2.2]{APS}
to one compact open $K_0\subseteq H$,
\[
 \omega=\bigoplus_{\tau\in\Irr K_0}\omega[\tau],\qquad
 \omega[\tau]\mid\omega^{\ker\tau},\qquad \omega^K\mid\omega .
\]
Restriction and induction at finite index preserve projectives and
$A\mid\operatorname{Ind}_{G^+}^G(A|_{G^+})$ by averaging.
Use the block decomposition \cite{Bern,FP} and the resolution
on the enlarged building \cite[\S3.4]{FP}. The suprema are attained since the dimensions lie in
$\{0,\ldots,w\}$.
\end{proof}

\prelim
\begin{lem}[A simple target in one block]\label{algtarget}
Let $A$ be finite over a central affine complex algebra $Z_0$.
For a nonzero finitely generated left $A$-module $P$ with
$p=\pd_A P<\infty$ one has
\[
 \Ext_A^p(P,A)\ne0,\qquad
 \Ext_A^p(P,X)\ne0\quad\text{for some simple left }A\text{-module }X.
\]
The same holds for right modules.
\end{lem}
\begin{proof}
The ring is noetherian. A length-$p$ resolution by finite projectives gives
\[
 \Ext_A^p(P,-)=E\otimes_A-,\qquad E=\Ext_A^p(P,A)\ne0.
\]
Indeed, $E=0$ would force $\Ext_A^p(P,-)=0$, contrary to the
definition of $p$ (use $\id_P$ if $p=0$).
Take a simple right quotient $E\onto S$. For a maximal ideal
$\mathfrak m$ in its $Z_0$-support, Nakayama gives
$S\mathfrak m\ne S$, hence $S\mathfrak m=0$. Thus $\dim_\C S<\infty$.
Take $X=S^*$ and use evaluation
\[
 E\otimes_A S^*\onto S\otimes_A S^*\onto\C.\qedhere
\]
\end{proof}

\prelim
\begin{prop}[Two tests for projective dimension]\label{apscor}
In the smooth category, with full Ext groups,
\begin{equation}\label{simpleext}
\begin{aligned}
 p(V,W)&=\max\{i:\exists\,\pi\in\Irr G,\ \Ext_G^i(\omega,\pi)\ne0\}\\
       &=\max\{i:\exists\,M\in\Irr G,\ \Lft_i M\ne0\}.
\end{aligned}
\end{equation}
In particular $p(V,W)=0$ if and only if $\T$ is exact.
\end{prop}
\begin{proof}
Take $P=e_{\mathfrak s}\omega^K$ attaining $p=p(V,W)$ in \eqref{detectpd}.
Lemma~\ref{finite} and \cite[Proposition~9.11, Theorem~9.12]{FP}
give the hypotheses of Lemma~\ref{algtarget} in this block.
Indeed, the torus algebra is finite over its finite-group invariants.
For the resulting simple $X$,
\[
 0\ne\Ext^p_{G^+}(P,X)\mid\Ext^p_{G^+}(\omega,X)
 \simeq\Ext^p_G(\omega,\operatorname{Ind}_{G^+}^G X).
\]
A composition series of the induction and \eqref{dualall} give
\[
 0\ne\Ext_G^p(\omega,\pi)\simeq\Lft_p(\pi^\vee)^*
 \qquad\text{for some }\pi\in\Irr G .
\]
Here $\pi$ is admissible.
Resolving $\omega$ gives $\Lft_i=0$ for $i>p$. Use $\Lft_i=L_i\T$.
\end{proof}

\subsection{Averaging and Jacquet modules}
Let $P_k=L_kU$, $1\le k\le w$, with opposite radical $\bar U$.
For a uniformiser $t$ of $F$ put $a=a_0^2$, where $a_0$ lies over
$(tI_k,1)$ in $L_k$. Write $e_K$ for normalised averaging.

\prelim
\begin{lem}[Averaging along a contracting element]\label{contract}
For $v$ in a smooth $G$-module $M$ there is a compact open
$K\subseteq\st_G(v)$ such that, for every $l\ge0$,
\[
    [e_K M(a^l)v]_U=[M(a^l)v]_U\quad\text{in }M_U .
\]
\end{lem}
\begin{proof}
Use \cite[Proposition~1.4.4 and Lemma~4.1.1]{Cass} in the identity
component. On a cover, work in a compact open subgroup missing the
nontrivial central sign. Near $1$ its section agrees with the two
unipotent lifts by continuity \cite[\S5.3]{FP}. Since $[a_0,L_k]$
has central exponent dividing two, $a$ centralises $L_k$. With
$K_J=K\cap J$ choose
\[
 K=K_UK_{L_k}K_{\bar U}\subseteq\st_G(v),\qquad
 a^{-1}K_{\bar U}a\subseteq K_{\bar U}.
\]
Then $v_l=M(a^l)v$ is fixed by $K_{L_k}K_{\bar U}$, whence
$[e_Kv_l]_U=[e_{K_U}v_l]_U=[v_l]_U$.
\end{proof}

\section{Fourier fibres and maximal rank}\label{s:geom}
\subsection{Exact functors}
Write $\Sch(X,L)=C_c^\infty(X,L)$, $\Sch(X)=\Sch(X,\C)$.
For a finite-dimensional additive $F$-space $U$ write $\wh U$ for its character group.

The following two operations will be used before and after taking
homology. Neither requires admissibility.

\prelim
\begin{lem}[Fourier fibres]\label{fibres}
For smooth $U$-modules the functors
\begin{equation}\label{germs}
 S\longmapsto S_{U,\chi}=\varinjlim_{C\ni\chi}\one_C S
                \qquad(C\subseteq\wh U\text{ compact open})
\end{equation}
are exact and jointly conservative. If $S_{U,\chi}=0$ for every
$\chi\ne1$, then $U$ acts trivially on $S$.
\end{lem}
\begin{proof}
By \cite[\S\S5.10--5.12]{BZ}, Fourier transform gives \eqref{germs}.
Idempotent cuts and filtered colimits are exact. For $s\in S$ choose a
compact open $C$ with $\one_Cs=s$. If every germ of $s$ vanishes,
\[
 C=\bigcup_{j=1}^m C_j,\qquad \one_{C_j}s=0
 \quad\Longrightarrow\quad s=\one_Cs=0
\]
by a disjoint refinement. Finally, $\chi(u)-1$ vanishes near $1$ for
each $u\in U$. Under the last hypothesis all germs of $(u-1)S$ vanish.
\end{proof}

\prelim
\begin{lem}[Heisenberg multiplicities]\label{heis}
Let $A$ be symplectic and $\rho_A$ the Schr\"odinger representation
of $\Heis(A)$ with central character $\psi$. In this central category
\begin{equation}\label{svn}
 \rho_A\otimes\Hom_{\Heis(A)}(\rho_A,L)\xrightarrow{\ \sim\ }L,
                   \qquad u\otimes f\longmapsto f(u).
\end{equation}
The multiplicity functor is exact, without a length condition.
\end{lem}
\begin{proof}
By Stone--von Neumann \cite[Chap.~2, Th.~I.2]{MVW} and
\cite[Proposition~2.4(c,d)]{Trias},
\[
 L\simeq\bigoplus_{i\in I}\rho_A,\qquad
 \End_{\Heis(A)}(\rho_A)=\C .
\]
Since $\rho_A$ is cyclic, $\Hom_{\Heis(A)}(\rho_A,L)\simeq\C^{(I)}$.
This gives \eqref{svn}, and every exact sequence in this category
splits. For $A=0$ take $\rho_A=\C_\psi$.
\end{proof}

\prelim
\begin{lem}[Regular factor]\label{regular}
For a unimodular group $J$ acting on $\Sch(J)$ by left translation,
\[
 \Tor_i^J(\Sch(J),B)=
 \begin{cases}
 B&i=0,\\
 0&i>0.
 \end{cases}
 \qquad [f\otimes b]\longmapsto\int_J f(g)g^{-1}b\dd g .
\]
\end{lem}
\begin{proof}
Apply \eqref{shapiro} with $J'=\{1\}$ and untwist the diagonal
action before integration. For projectivity of the regular module
see also \cite[Lemma~2.4]{APS}.
\end{proof}
\subsection{The mixed model}
Let $Y^\flat$ be the right $\dlt$-dual of the left space $Y^*$.
For a field $Y^\flat={}^{c}Y$. Write $a^\flat$ for the induced action.
Put $\Om_V=\omega_{V,\Wzero}$. In the model
$\Sch(\Hom_{\dlt}(Y^\flat,V),\Om_V)$ one has
\begin{align}
 (\omega(z)\Phi)(x)&=\psi_{x^*x}(z)\Phi(x),\nonumber\\
 (\omega(a)\Phi)(x)&=c_V(a)\nu(a)^{\ell d/2}\Phi(xa^\flat),\label{model}\\
 (\omega(g)\Phi)(x)&=\Om_V(g)\Phi(g^{-1}x).\nonumber
\end{align}
Here $z\in Z$, $a\in\GL(Y)$ and $g\in G$. The form $x^*x$ is the
pullback of the form on $V$. We identify $\widehat Z$ with forms of
this type on $Y^\flat$ via the oscillator pairing
$\psi_T(z)=\psi(\langle T,z\rangle/2)$, with the trace pairing
induced by $W$, using reduced trace and then field trace.
The coordinates in $Y\otimes\Wzero$ act by Heisenberg operators
through $x$. For fields see \cite[\S3.1]{CZA} and \cite[\S2]{AG}.
For quaternions the translation space is $V\otimes_{\dlt}Y^*$,
the shear $z$ multiplies by the phase $\psi(\langle x^*x,z\rangle/2)$,
and the Jacobian of $x\mapsto xa^\flat$ is $\nu(a)^{\ell d}$.

\prelim
\begin{lem}[Gram fibre]\label{fibre}
For every $M$ and $i\ge0$ one has
\begin{equation}\label{gram}
 C_T=\{x:x^*x=T\},\qquad
 \omega_T=\Sch(C_T,\Om_V),\qquad
 (\Lft_i M)_T=\Tor_i^G(\Sch(C_T,\Om_V),M) .
\end{equation}
Every subquotient of $\Lft_i M$ has rank at most $d$.
\end{lem}
\begin{proof}
Let $p(x)=x^*x$. Restriction to $C_T$ is onto by
\cite[p.~464, \S5.11]{BZ}. For a test function $f$,
\[
 f|_{C_T}=0\iff T\notin p(\supp f)
 \iff \one_{p^{-1}(U)}f=0
       \quad\text{for some compact open }U\ni T ,
\]
since $p(\supp f)$ is compact. This gives the stalk in \eqref{germs}.
Apply the exact fibre functor to a resolution of $M$ and use
$\rk(x^*x)\le d$.
\end{proof}

\prelim
\begin{lem}[Nonsingular part]\label{nonsing}
Let $Y=Y_0\oplus D$ with $\dim Y_0=e$, and let $T_0$ be nonsingular
on $Y_0^\flat$. Put $V_T=(Y_0^\flat,T_0)$ and
$W''=D\oplus\Wzero\oplus D^*$. The $Z_0$-fibre vanishes unless
$V\simeq V_T\perp C$. In this case, with the Heisenberg action,
\begin{equation}\label{nondeg}
 (\Lft_i M)_{Z_0,\psi_{T_0}}\simeq
 \omega_{V_T,W''}\otimes
 \Tor_i^{G(C)}(\omega_{C,W''},M|_{G(C)}).
\end{equation}
A change of splitting twists the coefficient by the corresponding character.
\end{lem}
\begin{proof}
Polarise along $Y_0$ and fix an isometric inclusion $\iota:V_T\into V$.
By Witt extension \cite[Ch.~7]{Scharlau} the fibre is $G\iota$, with
\[
 G(C)\backslash G\xrightarrow{\sim}G\iota,\qquad
 G(C)g\longmapsto g^{-1}\iota .
\]
Use inverse images on a cover. Pullback and transport of the
coefficient by $g$ identify the fibre representation with
\[
 \cind_{G(C)}^G(\omega_{V_T,W''}\otimes\omega_{C,W''}),
\]
with central signs on the pullback. Apply \eqref{shapiro}.
\end{proof}

\begin{cor}\label{faith}
If $r\ge d$, then $\T$ is faithful for every type I pair.
\end{cor}
\begin{proof}
Take $e=d$ and $V_T=V$ in \eqref{nondeg}. For $f:M\to N$,
\[
             \T f=0\ \Longrightarrow\
       1_{\omega_{V_T,W''}}\otimes f=0\ \Longrightarrow\ f=0 .
\]
On a cover the two signs on $G(0)$ cancel.
\end{proof}

\subsection{Maximal coefficients}\label{s:max}
Take $S\in\R(H)$ and $T$ with
\[
 S_T\ne0,\qquad e=\rk T=\rankZ S,\qquad n=r-e>0.
\]
Write $Y=Y_0\oplus D$, $\rad T=D^\flat$, $T_0=T|_{Y_0^\flat}$, and
\[
 W'=Y_0\oplus\Wzero\oplus Y_0^*,\qquad
 W''=D\oplus\Wzero\oplus D^*,\qquad Z=Z_0\oplus Z_\times\oplus Z_D
\]
for the two diagonal blocks and the cross block. For
$Q_D=\operatorname{Stab}_H(D)$ define the exact functor
\begin{equation}\label{BT}
 \B_T S=c_V^{-1}\otimes(R_{Q_D}S)_{Z_0,\psi_{T_0}},\qquad
 \gamma=\frac{\ell(e-m+n)-\eps}{2}.
\end{equation}
The twist concerns only $\GL(D)$. The functor $\B_T$ is defined
for any $S$. Its other actions are those of the stabiliser of
$\psi_{T_0}$ in the residual group of $W'$.

Write $N_D=\operatorname{rad}_u Q_D$. In Lemmas~\ref{residual}--\ref{max}
we assume maximality. If $H$ is orthogonal we also assume $n\geq2$.

\prelim
\begin{lem}[Residual action]\label{residual}
On the common pullback of the residual covers there is a smooth
module $L$ such that
\begin{align}
 S_{Z_0,\psi_{T_0}}&=\omega_{T_0,W''}\otimes L,\label{fj}\\
 S_{T_0\oplus R}&=\omega_{T_0,\Wzero}\otimes L_{Z_D,\psi_R}
                  \qquad(R\in\wh Z_D).\label{higherF}
\end{align}
The normal closure of $Z_D$ acts trivially on $L$.
\end{lem}
\begin{proof}
For $e=0$ take $L=S$. Otherwise put
\[
 A=(Y_0^\flat,T_0)\otimes W'',\qquad
 L=\Hom_{\Heis(A)}(\rho_A,S_{Z_0,\psi_{T_0}}).
\]
Here the radical for $Y_0$ maps to $\Heis(A)$ via $T_0$.
Use \eqref{svn} with residual action
$f\mapsto S_{Z_0,\psi_{T_0}}(g)f\omega_{T_0,W''}(g)^{-1}$.
In the variable $u:D^\flat\to Y_0^\flat$, the pairing with
$Z_\times$ is perfect since $T_0$ is nonsingular. Thus $Z_\times$ acts by all modulations. By \eqref{germs},
\[
 \Sch(\Hom_{\dlt}(D^\flat,Y_0^\flat),\omega_{T_0,\Wzero})_{Z_\times,1}
 \xrightarrow{\ \sim\ }\omega_{T_0,\Wzero},\qquad [f]\mapsto f(0).
\]
Taking the $Z_D$-fibre gives \eqref{higherF}. For $R\ne0$ the rank is $e+\rk R>e$,
so $L_{Z_D,\psi_R}=0$. Apply Lemma~\ref{fibres} and conjugate.
\end{proof}

\prelim
\begin{lem}[Dilations]\label{dilate}
Let $t$ be a uniformiser of $F$ and $a_i(s)$ scale the $i$th pair
in $W''$ by $(s,s^{-1})$. Each $a_i(t^2)$ acts by a unitary scalar on
\[
                  A_D=(c_V\nu^{\ell e/2})^{-1}\otimes S_T .
\]
\end{lem}
\begin{proof}
For nonorthogonal $H$ choose an invertible diagonal entry $z$
of the required symmetry. With $D_z=\operatorname{diag}(z,1)$,
\[
 \left\langle
 \begin{pmatrix}1&sz\\0&1\end{pmatrix},
 \begin{pmatrix}1&0\\sz^{-1}&1\end{pmatrix}:s\in F
 \right\rangle=D_z\SL_2(F)D_z^{-1}\ni a_i(t).
\]
Both root groups lie in conjugates of $Z_D$. For orthogonal $H$
use $i\ne j$ and $z=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$
in the block version. Exchanging the $j$th vector with its dual
gives the second factor in
\[
 (a_i(t)a_j(t))(a_i(t)a_j(t)^{-1})=a_i(t^2).
\]
Thus $a_i(t^2)$ acts on $L$ by a central sign by Lemma~\ref{residual}.
In \eqref{higherF} the oscillator contributes $c_{T_0}\nu^{\ell e/2}$
at $u=0$, with $|c_{T_0}/c_V|=1$.
\end{proof}

\prelim
\begin{lem}[Removing the radical]\label{remove}
The quotient map induces
\[
 S_T\xrightarrow{\sim}(S_{N_D})_{Z_0,\psi_{T_0}}.
\]
The elementary matrices in $\GL(D)$ act trivially on $A_D$.
\end{lem}
\begin{proof}
Write $\rho$ for the action on $A_D$. For a root coordinate $u$
of weight $\lambda=t^{\pm2}$, Lemma~\ref{dilate} gives
\[
 \rho(u((\lambda-1)s))=[\rho(a_i(t^2)),\rho(u(s))]=1 .
\]
Since $\lambda-1\ne0$, the whole coordinate acts trivially.
This applies to the elementary matrices, the shears $Y_0\to D$
and the coordinates of $D\otimes\Wzero$ modulo $Z_D$.
All preserve $\psi_T$. The last two families, $Z_D$ and $Z_\times$
generate $N_D$. Thus the two quotients impose the same relations.
\end{proof}

\prelim
\begin{lem}[Maximal coefficients]\label{max}
Let $\Jac$ denote normalised Jacquet restriction on $\GL(D)$ to
its minimal Levi. In $\Jac\B_T S$ the central uniformisers of its
$n$ factors have simultaneous eigenvectors with real exponents
\begin{equation}\label{ordered}
 x_j=\gamma+\ell\big(j-(n+1)/2\big),\qquad 1\le j\le n .
\end{equation}
If $\dlt=E$ is a field, then
\[
  0\ne\B_T S|_{\GL(D)}
     \simeq\bigoplus_\eta((\eta\circ\det)\nu^\gamma)^{\oplus m_\eta},
          \qquad |\eta|=1 .
\]
\end{lem}
\begin{proof}
By Lemma~\ref{remove} the minimal Jacquet functor adds only the
normalising factor. The two twists are
\[
 \nu^{\ell e/2}\delta_{Q_D}^{-1/2}=\nu^\gamma,\qquad
 \delta_{\min}^{-1/2}=\bo_{j=1}^n\nu^{\ell(j-(n+1)/2)} .
\]
After untwisting, a common positive power of each central uniformiser
acts by a scalar. The commuting operators are simultaneously
diagonalisable since $X^b-z$ is separable for $b>0$, $z\ne0$.
Over a field $A_D$ factors through $\det$. A unitary twist reduces
the action to the compact group $E^\times/\langle t^2\rangle$.
\end{proof}

\subsection{One calculation in Kudla's filtration}
Set $h=d-e$ and $W'=W_n$. For any $T=T_0\oplus0$ consider
$\B_T\omega$ as a $\GL(D)\times G$-module. By
\cite[Lemma~5.1]{AG} and \cite[Lemma~4.2]{GSQ}, its layer $K_j$
is induced from $P_{n-j,j}\times P_j$ with data
\begin{equation}\label{kudla}
 \nu^{\lambda_j}|_{\GLD{n-j}}\bo\Sch(\mathcal I_j)\bo
       (\omega_{V_j,W'})_{Z_0,\psi_{T_0}},\qquad
 \lambda_j=\frac{\ell(d-m+n-j)-\eps}{2}.
\end{equation}
Here $P_{p,q}$ is the upper two-block parabolic,
$0\le j\le\min(n,w)$ and zero-size factors are omitted.
The isomorphism space $\mathcal I_j$ is a torsor for the two
general linear $j$-blocks. It carries the left and right regular
actions, with source twist $c_W$.
\prelim
\begin{lem}[Exponent comparison]\label{compare}
If $K_j\ne0$, then $V_j\simeq V_T\perp C_j$ and $2j\le h$.
For $j<n$ the largest exponent of the fixed block is
\begin{equation}\label{excess}
 \lambda_j+\frac{\ell(n-j-1)}2=x_n+\frac{\ell(h-2j)}2 .
\end{equation}
If $2j=h$, then $\Tor_i^G(K_j,M)=0$ for every $i>0$.
\end{lem}
\begin{proof}
The embedding is forced by the Gram fibre for $Y_0$.
For quaternions the exponent in \cite[Lemma~4.2]{GSQ}, with
$U=W$, is
\[
 (d+\sgnV/4)-(m-\sgnV/4)+n-j
   =d-m+n-j-\eps/2 .
\]
For $j<n$ substitute \eqref{ordered} in \eqref{kudla}.
At equality $C_j=0$, so \eqref{nondeg} is acyclic in positive degrees
on the residual group. Apply \eqref{diag} on the source.
Remove the regular factor by Lemma~\ref{regular}.
Target induction commutes with homology by exactness and the compact
model.
\end{proof}

\section{Positive degrees}\label{s:positive}
Let $i>0$, $S=\Lft_i M\ne0$, $S_T\ne0$ and $e=\rankZ S=\rk T$.
Keep $n=r-e$ and $h=d-e$.

\subsection{Localisation at ordered exponents}
\prelim
\begin{lem}[Elimination of the shorter layers]\label{eliminate}
Suppose $n>0$ and either $H$ is not orthogonal or $n>1$.
For a joint eigenvalue $z$ in Lemma~\ref{max}, let $(-)_z$ denote
localisation over the Laurent polynomial algebra of the central uniformisers.
Then
\[
 \Tor_i^G((\Jac K_j)_z,M)\ne0\quad\Longrightarrow\quad j=n,\quad 2n<h .
\]
\end{lem}
\begin{proof}
Lemma~\ref{compare} excludes $2j>h$ and gives vanishing for
$2j=h$ after the exact functors $\Jac$ and $(-)_z$. Suppose
$2j<h$ and $j<n$. In each shuffle of the geometric lemma
\cite[2.12]{BZ} a fixed coordinate has exponent
\[
 x_n+\ell(h-2j)/2>x_n=\max_{1\le b\le n}x_b .
\]
Its scalar differs in absolute value from the corresponding
coordinate of $z$. Localisation kills that piece.
\end{proof}

\prelim
\begin{prop}[Stabiliser of a nonsingular form]\label{stabiliser}
Unless $H$ is orthogonal and $n=1$, there is a decomposition
\begin{equation}\label{geom}
 V\simeq\Hyp^n\perp V_T\perp C,\qquad
 \Tor_i^{G(C)}\big(\omega_{C,\Wzero},(R_{P_n}M)|_{G(C)}\big)\ne0 .
\end{equation}
Here $V_T$ represents $T_{\nd}$, $R_{P_0}=\id$ and the convention
of Lemma~\ref{nonsing} applies. In particular $i\le\wi(C)$.
\end{prop}
\begin{proof}
For $n=0$ use \eqref{nondeg}. For $n>0$ let $z$ be a joint
eigenvalue in Lemma~\ref{max}. Then
\[
 0\ne(\Jac\B_T S)_z=\Tor_i^G((\Jac\B_T\omega)_z,M).
\]
The filtration and Lemma~\ref{eliminate} give
\[
 0\ne\Tor_i^G((\Jac K_n)_z,M)
   =\big(\Jac\Tor_i^G(K_n,M)\big)_z ,
\]
since both target functors are exact. Use \eqref{diag},
Lemma~\ref{regular} and \eqref{nondeg} for $(V_n,W_n)$.
The building bound gives $i\le\wi(C)$.
\end{proof}

\subsection{An orthogonal target with one remaining block}\label{s:odd}
\prelim
\begin{lem}[Dilation on the null cone]\label{dilationcone}
For $V$ symplectic of dimension $2t>0$ and $W$ isotropic orthogonal,
a lift of $\varpi I_t$ has no eigenvector in the minimal Jacquet
module of $\omega$.
\end{lem}
\begin{proof}
Before normalisation the Siegel quotient is
\[
 \Sch(\mathcal N),\qquad
 \mathcal N=\{x:F^t\to W:x^*x=0\}
\]
by the source version of \eqref{gram}. Dilation acts up to a scalar.
For $a$ this dilation,
\[
 af=\lambda f,\quad\lambda\ne0,\quad f(x)\ne0
 \ \Longrightarrow\ \varpi^{\Z}x\subseteq\supp f
 \ \Longrightarrow\ x=0 .
\]
Isotropy of $W$ makes $0$ nonisolated in $\mathcal N$, so
$\ker(a-\lambda)=0$. Exact Jacquet restriction to the diagonal torus preserves
injectivity. Normalisation rescales $a$.
\end{proof}

\prelim
\begin{lem}[The top degree on a split torus]\label{koszul}
For $t>0$ let $T=(F^\times)^t$, $T^0=(\mathfrak o_F^\times)^t$,
and let $a_j$ have $\varpi$ in position $j$ and $1$ elsewhere.
For a smooth $T$-module $A$,
\[
 H_t(T,A)=\bigcap_{j=1}^t\ker(a_j-1\mid A^{T^0}).
\]
\end{lem}
\begin{proof}
Compact averaging identifies $A_{T^0}$ with $A^{T^0}$.
Use the top differential in the Koszul resolution of the trivial
module for $T/T^0\simeq\Z^t$.
\end{proof}

\prelim
\begin{lem}[Cuspidal projective dimension]\label{cusppd}
Let $L$ be a Levi of a symplectic group or its metaplectic cover.
For an irreducible cuspidal $\rho$ of $L$,
\[
 \pd_L\rho=q,\qquad
 q=\text{split rank of the centre of the underlying Levi}.
\]
\end{lem}
\begin{proof}
By \cite[Corollary~9.2 and Proposition~9.4]{FP} the block corresponds
to right modules over an algebra $A$ finite over its affine centre.
The image $X$ of $\rho$ is simple, hence finite-dimensional over
$\C$ by the central support argument in Lemma~\ref{algtarget}.
The building bound gives $p=\pd_A X<\infty$. Lemma~\ref{algtarget}
and \cite[Proposition~9.7]{FP} yield
\[
 \Ext_A^p(X,A)\ne0,\qquad \Ext_A^i(X,A)=0\quad(i\ne q).
 \qedhere
\]
\end{proof}

\prelim
\begin{lem}[An isotropic orthogonal target]\label{symplectic}
If $V$ is symplectic of dimension $2t>0$ and $W$ is isotropic
orthogonal, then $p(V,W)\le t-1$, also on the metaplectic cover.
\end{lem}
\begin{proof}
If $\Lft_t\ne0$, take $M$ simple with $\Lft_t M\ne0$ by
Proposition~\ref{apscor}. Embed $M\into i_P^G\rho$ with $\rho$ cuspidal.
The building bound and \eqref{diag} give
\[
 0\ne\Lft_t M\into\Lft_t(i_P^G\rho)
       \simeq\Tor_t^{L_P}(R_P\omega,\rho).
\]
Up to the cover, write $L_P=\prod_{\alpha=1}^q\GL_{d_\alpha}
\times\Sp_{2t_0}$. Lemma~\ref{cusppd} gives
\[
 t\le\pd_{L_P}\rho=q\le\sum_\alpha d_\alpha=t-t_0\le t .
\]
Thus $t_0=0$ and all $d_\alpha=1$. Untwist the cover by the
genuine character on the Siegel Levi. The two signs cancel and
$\rho$ becomes a character. By Lemma~\ref{koszul},
$\prod_j a_j=\varpi I_t$ has an eigenvector in $R_P\omega$,
contrary to Lemma~\ref{dilationcone}.
\end{proof}

\begin{proof}[Proof of \eqref{rineq} and the upper bound in \eqref{pdineq}]
In \eqref{geom},
\[
  w\ge n+i,\qquad d\ge2n+e+2i,\qquad n=r-e .
\]
In the excluded case $e=r-1$. Restrict to $T_0$ and apply
\eqref{nondeg}. The residual target has Witt index one.
The residual source has positive dimension since $i>0$.
Lemma~\ref{symplectic} gives
\[
 i\le (d-e)/2-1,\qquad w=d/2 .
\]
Both cases imply \eqref{rineq}. As $e\le r$, one has
$i\le w$ and $2i\le d-r$. Use \eqref{simpleext}.
\end{proof}

\section{First occurrence and the lower bounds}\label{s:first}
In a fixed enhanced tower $W[s]=\Wzero\perp\Hyp^s$ write
\[
 \Lft_i(U,s;N)=H_i(G(U),\omega_{U,W[s]}\otimes N),\qquad
 f_U(N)=\min\{s:\Lft_0(U,s;N)\ne0\}.
\]
All tower indices below are Witt indices. A simultaneous character
twist on a tower is absorbed by the inverse twist of $N$.

\subsection{Moving up one level}
\prelim
\begin{lem}[Generic line induction]\label{generic}
For finite-length $N$ with $f_U(N)=s$ there is a finite-length
$N'$ with $f_{U\perp\Hyp}(N')=s+1$. If $\Lft_i(U,t;N)=0$
for $i>0$, $0\le t\le s$, the same vanishing holds for $N'$ through $s+1$.
\end{lem}
\begin{proof}
Let $c$ be the line splitting, $N'=(c^{-1}\nu^x)\rt N$, and use
the sign $\eps$ of the source $U$.
For the two strata in Lemma~\ref{step}, \eqref{diag} gives
\[
\begin{array}{c|c}
\text{stratum}&\text{contribution at level }t\\ \hline
0 &0\quad\text{if }\nu^x\chi_{0,t}\ne1\\
1 &\chi_{x,t}\rt\Lft_i(U,t-1;N)\quad(t>0).
\end{array}
\]
By \eqref{moduli}, with $q=\dim_\dlt U$ and $m_t=\dim_\dlt W[t]$,
\[
 \chi_{0,t}=\nu^{(\ell(m_t-q-1)+\eps)/2}.
\]
The character $\chi_{x,t}$ is transported by the regular factor.
Choose
\[
 x\in\Z,\qquad 2x\ne\ell(q+1-m_t)-\eps
                    \quad(0\le t\le s+1).
\]
A central uniformiser now acts on row $0$ by a scalar different
from $1$, hence this row has zero homology. For row $1$ apply
Lemma~\ref{regular}. It is absent at $t=0$, and for $t>0$
induction detects nonvanishing.
\end{proof}

\prelim
\begin{lem}[Ends of a tower]\label{ends}
For $q=\dim_{\dlt}U$ the indices $0,q$ both occur on simple inputs.
For complementary enhanced towers and a simple $N$,
\begin{equation}\label{conservation}
                  f_U(N)+f'_U(N)=q .
\end{equation}
\end{lem}
\begin{proof}
For bottom dimensions $b_0,b'_0$, Sun--Zhu
\cite[Propositions~1.6--1.7 and Theorem~1.10]{SZ} applied to $N^\vee$ give
\[
 (b_0+2f_U(N))+(b'_0+2f'_U(N))=2q+b_0+b'_0 .
\]
It suffices to realise $0$ in each tower. At the bottom, take a
nonzero summand $e_{\mathfrak s}\omega_0^K$ in Lemma~\ref{finite}.
Finite generation gives a simple quotient $\rho$, whence
\[
 \omega_0\longrightarrow e_{\mathfrak s}\omega_0^K\onto\rho
 \ \Longrightarrow\
 \Hom_{G(U)}(\omega_0,\operatorname{Ind}_{G(U)^+}^{G(U)}\rho)\ne0 .
\]
For any simple quotient $\pi$ of the image, evaluation gives
$f_U(\pi^\vee)=0$. Interchanging towers gives the other endpoint,
with the determinant twist for an orthogonal source.
\end{proof}

\subsection{Two compact groups}
Suppose $U$ is anisotropic. In a split tower, after a common twist,
the level-$s$ module is $\Sch(U^s)$. We need a single construction for
\begin{equation}\label{middlecases}
\begin{array}{c|ccc}
 U&q=\dim_\dlt U&t=\lfloor q/2\rfloor&s=q-t\\ \hline
 \text{quadratic}&4&2&2\\
 \text{quaternionic skew-Hermitian}&3&1&2 .
\end{array}
\end{equation}
For $B\subseteq U$ write $G(B)$ for the pointwise stabiliser of
$B^\perp$. All subspaces are nondegenerate for the given form.

\prelim
\begin{lem}[Compression]\label{compress}
In \eqref{middlecases} there are $X\in\Lie G(U)$ and a $t$-plane $L$
such that, for the trace pairing on $\End_\dlt U$,
\[
 X\perp\Lie G(L),\qquad
 X\not\perp\Lie G(B)\quad(\dim_\dlt B=t+1).
\]
\end{lem}
\begin{proof}
Choose a nonsingular auxiliary form $\beta$ of opposite symmetry,
alternating in dimension four and quaternionic Hermitian
$\Hyp\perp\langle1\rangle$ in dimension three. Take $L$ totally
$\beta$-isotropic and define $X$ by
\[
 \beta(u,v)=\langle u,Xv\rangle_U,\qquad X^*=-X,\qquad \ker X=0.
\]
For the projection $p_B$ along $B^\perp$, orthogonality of the two
adjoint eigenspaces under reduced trace gives
\[
 X\perp\Lie G(B)\iff p_BX|_B=0\iff XB\subseteq B^\perp .
\]
The last inclusion holds for $L$ and fails if $2\dim_\dlt B>q$.
\end{proof}

Fix $X,L$ as above and an $\mathfrak o_F$-order
$\Lambda\subseteq\End_\dlt U$. Write $\ell_X(Y)=\trd(XY)$.

\prelim
\begin{lem}[A uniform trace bound]\label{uniform}
There is an integer $m_0$ such that each $(t+1)$-plane $B$ admits
$Y_B\in\Lambda\cap\Lie G(B)$ with $v_F(\ell_X(Y_B))\le m_0$.
\end{lem}
\begin{proof}
By Lemma~\ref{compress} and scaling, choose $Y_B$ with
$\ell_X(Y_B)\ne0$. For $B'$ near $B$,
\[
 p_{B'}Y_Bp_{B'}\in\Lambda\cap\Lie G(B'),\qquad
 v_F(\ell_X(p_{B'}Y_Bp_{B'}))=v_F(\ell_X(Y_B)).
\]
Indeed $p_{B'}$ is continuous since all subspaces are nondegenerate.
Take a finite subcover of the compact Grassmannian.
\end{proof}

\prelim
\begin{lem}[One character for all stabilisers]\label{liechar}
There is a compact open $K\subseteq G(U)$ with a character $\xi$ satisfying
\[
 \xi|_{K\cap G(L)}=1,\qquad
 \xi|_{K\cap G(B)}\ne1\quad(\dim_\dlt B=t+1).
\]
\end{lem}
\begin{proof}
Choose $c$ with $\psi(\varpi^c\ell_X(\Lambda))=1$. For $b\ge1$ put
\[
 K=G(U)\cap(1+\varpi^b\Lambda),\qquad
 \xi(g)=\psi\big(\varpi^{-2b+c}\ell_X(g-1)\big).
\]
This is a character since $(g-1)(g'-1)\in\varpi^{2b}\Lambda$.
For $g\in K\cap G(L)$,
\[
 g-1=p_L(g-1)p_L,\qquad p_LXp_L=0
       \quad\Longrightarrow\quad \ell_X(g-1)=0 .
\]
Take $Y=\varpi^b uY_B$, $u\in\mathfrak o_F$, from Lemma~\ref{uniform}.
Since $Y^*=-Y$ and $(1-Y)^{-1}\in\Lambda$,
\[
 g_Y=(1+Y)(1-Y)^{-1}\in K\cap G(B),\qquad
 g_Y-1-2Y=2Y^2(1-Y)^{-1}\in\varpi^{2b}\Lambda .
\]
Thus $\xi(g_Y)=\psi(2\varpi^{c-b}u\ell_X(Y_B))$.
If $\psi$ has conductor $\varpi^f\mathfrak o_F$, take
\[
      b>c+v_F(2)+m_0-f .
\]
Then $c-b+v_F(2)+v_F(\ell_X(Y_B))<f$ for every $B$.
Varying $u$ proves nontriviality.
\end{proof}

\prelim
\begin{lem}[The middle index]\label{compactquat}
In both rows of \eqref{middlecases} some simple input starts at $s=2$
in the split tower.
\end{lem}
\begin{proof}
By restriction to the compact orbit $Kv$ and compact semisimplicity,
\[
 \Hom_K(\xi,\Sch(U^j))\ne0
 \iff \exists\,v\in U^j,\quad \xi|_{K_v}=1 .
\]
Indeed restriction is onto by \cite[\S5.11]{BZ}, and a nonzero
function is nonzero at some $v$. Use Lemma~\ref{liechar} with
\[
 \begin{array}{c|c|c}
 j & v & K_v\\ \hline
 s & \text{a basis of }L^\perp & K\cap G(L)\\
 <s & \text{any tuple} & \supseteq K\cap G(B),
       \quad B\subseteq\langle v\rangle^\perp,\ \dim B=t+1 .
 \end{array}
\]
Take the dual of a simple $G(U)$-summand at level $s$ containing $\xi$.
\end{proof}

\subsection{Filling the tower}
\prelim
\begin{lem}[Odd unitary towers]\label{oddunit}
For an anisotropic unitary plane, some simple input has indices
$(1,1)$ in the two towers with bottom dimensions $(1,1)$.
\end{lem}
\begin{proof}
Fix trivial central character on $G(U)$. The two scalar circles
on each bottom act through one circle up to twist. Thus the target
character is fixed. By Howe duality,
\[
 \#\{N\in\Irr(G(U)/Z(G(U))):f_U(N)=0\}\le1
\]
in each tower. The compact quotient is infinite, so choose a simple
input absent at both bottoms. By \eqref{conservation},
$f_U,f'_U>0$ and $f_U+f'_U=2$.
\end{proof}

\prelim
\begin{lem}[Anisotropic sources]\label{compactfields}
For anisotropic $U$ every $0\le s\le q$ occurs on a simple input.
\end{lem}
\begin{proof}
Use \cite[Propositions~1.6--1.7]{SZ} and \eqref{conservation}.
For $q\le1$ apply Lemma~\ref{ends}. In a split tower $\Sch(U)$
contains a nontrivial simple summand after untwisting, giving
index $1$ for $q\ge2$. By conservation the split towers require only the following indices.
\[
\begin{array}{c|c|c}
 U &q&\text{indices needed in a split tower}\\ \hline
 \text{quadratic}&2,3,4&1,\ \text{also }2\text{ if }q=4\\
 \text{quaternionic skew-Hermitian}&2,3&1,\ \text{also }2\text{ if }q=3\\
 \text{unitary, even tower}&2&1.
\end{array}
\]
Apply Lemma~\ref{compactquat} in the two middle cases and take
complements. Quaternionic Hermitian and symplectic sources have $q\le1$.

Use Lemma~\ref{oddunit} for the odd unitary towers.
\end{proof}

\prelim
\begin{prop}[All first indices]\label{all}
In every tower, for $0\le s\le q$, some finite-length $N$ has $f_U(N)=s$.
\end{prop}
\begin{proof}
Use Lemmas~\ref{ends} and \ref{compactfields}.
If $0<s<q$ and $U$ is isotropic, apply induction to
$(U\ominus\Hyp,s-1)$ and then Lemma~\ref{generic}.
\end{proof}

\subsection{An obstruction on a source Levi}
\prelim
\begin{lem}[A character of a general linear group]\label{charpd}
For any nonzero sum $A$ of copies of a character of $\GLD{j}$,
$\pd_{\GLD{j}} A=j$.
\end{lem}
\begin{proof}
The enlarged building gives the upper bound. Apply $\Jac$ and
restrict to $\Z^j$, generated by one central uniformiser per factor.
The Jacquet functor preserves projectives by exact adjunction.
Restriction does too. In the double coset formula for a compact
induction each stabiliser is a finite subgroup of $\Z^j$, hence trivial. The Koszul resolution gives
projective dimension $j$ for the resulting nonzero sum of characters.
\end{proof}

\prelim
\begin{lem}[Isolating the zero layer]\label{zerolayer}
Let $1\le j\le w$ and $f_{V_j}(N)=r$. Write $\chi_j$ for the normalised
character of the zero layer in $R_{P_j}\omega$. Then
\begin{equation}\label{zero}
 (R_{P_j}\omega\otimes N)_{G_j}\simeq
 \chi_j\otimes\Lft_0(V_j,r;N)\ne0 .
\end{equation}
If
\begin{equation}\label{higher}
 \Lft_i(V_j,t;N)=0\quad(i>0,\ 0\le t\le r),
\end{equation}
then $\Tor_i^{G_j}(R_{P_j}\omega,N)=0$ for $i>0$.
\end{lem}
\begin{proof}
In the filtration of Lemma~\ref{step} the index $u$ uses
$\Lft_i(V_j,r-u;N)$. For $u>0$ this vanishes in degree zero.
The zero layer is a quotient, so right exactness gives \eqref{zero}.
Under \eqref{higher} every layer is acyclic in positive degrees.
\end{proof}

\prelim
\begin{prop}[The Levi obstruction]\label{obstruct}
Under Lemma~\ref{zerolayer}, $p(V,W)>0$. Under \eqref{higher},
$p(V,W)\ge j$.
\end{prop}
\begin{proof}
Both arrows in
\[
 A\longmapsto R_{P_j}A\longmapsto (R_{P_j}A\otimes N)_{G_j}
\]
preserve projectives, the second by testing compact inductions from
product subgroups. Untwist the covering character. The image of
$\omega$ has projective dimension $j$ by \eqref{zero} and
Lemma~\ref{charpd}. Under \eqref{higher}, a resolution of $\omega$
maps to a resolution by Lemma~\ref{zerolayer}.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{threshold} and \ref{bounds} except full faithfulness]
If $w>0$ and $r\le d-2$, apply Proposition~\ref{all} to $V_1$
and Proposition~\ref{obstruct} with $j=1$. For $L>0$ put
\[
 j=L,\qquad s=w-j=(r-a)_+,\qquad 0\le r-s\le a .
\]
On $V_w$ start at $r-s$. Compactness gives positive-degree
vanishing. Apply Lemma~\ref{generic} $s$ times to reach $V_j$ and
use \eqref{higher}. This proves \eqref{pdineq} and hence \eqref{threx}.
The stated equalities follow by substitution.
If $r<d$, Lemma~\ref{ends} supplies $N\ne0$ with $f_V(N)=d$.
Then $\T N=0$ and $\T(\id_N)=0$. Use Corollary~\ref{faith}.
\end{proof}

\section{Recovery and localisation in degree zero}\label{s:loc}
Throughout \S\S\ref{s:loc}--\ref{s:end} assume \eqref{range}.
Thus $\dlt=E$, $\ell=1$, $\GL_j=\GL_j(E)$ and $\nu=|\det|_E$.

\subsection{Splittings under hyperbolic reduction}
Fix the splitting data along both towers as in \cite[\S\S2.5,2.8]{AG}.
Adjoining a hyperbolic plane uses the pullback action of
\cite[\S1, (5)]{SZ}. Use multiplication of lifts on a covering Levi
(Lemma~\ref{levsign}).

\prelim
\begin{lem}[The hyperbolic factor]\label{hyper}
For $V=X_k\oplus V_k\oplus X_k^*$ one has
\[
 \omega_{V,W}|_H\simeq
 \Sch(X_k^*\otimes_E W)\otimes\omega_{V_k,W}|_H,\qquad
 c_{V_k}=c_V,\qquad c_{W_j}=c_W .
\]
The last two equalities are on the common general linear blocks.
Evaluation at zero on the first factor is $H$-equivariant.
\end{lem}
\begin{proof}
The hyperbolic model of \cite[\S1, (5)]{SZ} gives
$(h\phi)(x)=\phi(h^{-1}x)$ on the first factor. In particular
$(h\phi)(0)=\phi(0)$. Hyperbolic reduction preserves parity and,
for quadratic spaces, signed discriminant. In the unitary case we
fixed the same pair of splitting characters throughout the towers.
Thus \cite[\S2.8 and Lemma~5.1]{AG} gives the same $c_V$,
including the genuine determinant factor on a common cover. Interchange $V,W$ for
the last equality.
\end{proof}

\subsection{Recovery at rank \texorpdfstring{$d$}{d}}
Fix $Y=Y_0\oplus D$ and $T$ with $\rad T=D^\flat$ and an isometry
$(Y_0^\flat,T_0)\simeq V$. The coordinates $Y_0\otimes\Wzero$
on $S_T$ give the Heisenberg action for $V\otimes\Wzero$ with the
prescribed central character. Denote this group by $\Heis_0$ and put
\begin{equation}\label{topfun}
 \F S=\Hom_{\Heis_0}(\Om_V,S_T),\qquad
 h\cdot f=c_V(\widetilde a_h)^{-1}
                  S_T(\widetilde a_h) f\Om_V(h)^{-1}.
\end{equation}
Here $a_h^\flat=h_{\lin}$ on $Y_0^\flat$ and $a_h=1$ on $D$.
Throughout, $G_{\lin}$ denotes the underlying isometry group.
The sign of the lift $\widetilde a_h$ cancels. The last factor gives
the genuine sign when $G$ is covered. Smoothness follows by fixing
one cyclic Schr\"odinger vector and its image. Equations
\eqref{germs} and \eqref{svn} give exactness.

\prelim
\begin{lem}[Untwisting on a cover]\label{untwist}
Let $x_1:Y^\flat\to V$ be the fixed projection. If $T=x_1^*x_1$, then
\[
 \Sch(C_T,\Om_V)\otimes M\xrightarrow{\sim}
 \Sch(G_{\lin},\Om_V\otimes M)
\]
by the rule
\[
 \Phi\otimes v\longmapsto
 [\,\bar g\mapsto\Om_V(g)^{-1}\Phi(\bar g x_1)\otimes M(g^{-1})v\,],
 \qquad g\mapsto\bar g\in G_{\lin}.
\]
The diagonal $G$-action becomes left translation.
\end{lem}
\begin{proof}
For $x\in C_T$, $\rk T=d$ forces $\im x=V$ and $\ker x=\rad T$.
Thus $\bar g\mapsto\bar g x_1$ identifies $G_{\lin}$ with $C_T$.
Changing $g$ to $zg$ multiplies the two factors by the same sign
$\zeta(z)^{-1}$, with $\zeta^2=1$. The pointwise inverse uses
$\Om_V(g)\otimes M(g)$. It preserves compactly supported smooth
tests by local sections and finite clopen partitions. Substitution
in \eqref{model} gives the translation action.
\end{proof}

\prelim
\begin{lem}[Top coefficient]\label{torsor}
One has $\F\T\simeq\id$ naturally. For $M\ne0$ and $\rk T=d$,
\[
   (\T M)_T\ne0 \quad\Longleftrightarrow\quad T_{\nd}\simeq V.
\]
\end{lem}
\begin{proof}
By \eqref{gram} the rank-$d$ fibre is empty unless $T_{\nd}\simeq V$.
In the remaining orbit apply Lemmas~\ref{untwist} and \ref{regular}.
Writing $f(g)=\Om_V(g)^{-1}\Phi(\bar g x_1)$ on $G$, we obtain
\begin{equation}\label{inttop}
 (\T M)_T\xrightarrow{\sim}\Om_V\otimes M,\qquad
 [\Phi\otimes v]\longmapsto
 \int_{G_{\lin}}f(g)\otimes M(g^{-1})v\dd\bar g .
\end{equation}
The action $f(g)\mapsto c_V(\widetilde a_h)\Om_V(h) f(gh)$
becomes $c_V(\widetilde a_h)\Om_V(h)\otimes M(h)$,
and $\Heis_0$ acts on the first factor. Apply \eqref{topfun}.
\end{proof}

\subsection{The determinant character}
Keep the decomposition $Y=Y_0\oplus D$ of \S\ref{s:max}.
Let $e=\rk T<d$ and $h=d-e$. Then $n=r-e\geq h>0$.
For a unitary character $\eta$ of $E^\times$ write
$\chi_\eta=(\eta\circ\det)\nu^\gamma$ on $\GL_n$ and
\begin{equation}\label{point}
 A=\gamma-\frac{n-1}{2}=\frac{e-m+1-\eps}{2},\qquad
 \cc_\eta=\scusp(\chi_\eta)=\{\eta\nu^{A+i}:0\leq i<n\}.
\end{equation}
Write $[a,b]$ for the multiset $\{\nu^a,\nu^{a+1},\ldots,\nu^b\}$.
For a Bernstein point $x$, $L_x$ denotes block projection followed
by localisation of the centre at $x$ \cite{Bern,Helm}.
This functor is exact and commutes with coinvariants for a commuting group. It fixes every simple module with Bernstein character $x$.

\prelim
\begin{lem}[Localisation and a character quotient]\label{locchar}
Let $L$ be a smooth $\GL_n$-module, $\chi$ a character and
$x=\scusp(\chi)$. Then
\[
   L_{\GL_n,\chi}\xrightarrow{\sim}(L_x)_{\GL_n,\chi}.
\]
This identification respects all commuting actions.
\end{lem}
\begin{proof}
For any vector space $A$ the centre acts on $\chi\otimes A$
by evaluation at $x$. A map $f$ to this module factors through
the block of $x$ and extends uniquely by
$\widetilde f(v/s)=s(x)^{-1}f(v)$ for $s(x)\ne0$. Thus
\[
 \Hom_{\GL_n}(L_x,\chi\otimes A)
  \xrightarrow{\sim}\Hom_{\GL_n}(L,\chi\otimes A).
\]
Both sides represent maps from the indicated quotients to $A$.
\end{proof}

\prelim
\begin{lem}[Localisation with a fixed block]\label{fixed}
Let $\sigma$ be a character of $\GL_p$, $C=\scusp(\sigma)$ and
$U$ any smooth $\GL_q$-module. Then
\begin{equation}\label{locind}
  (\sigma\times U)_x\simeq
  \begin{cases}
   \sigma\times U_{x\smallsetminus C},& C\subseteq x,\\
   0,& C\not\subseteq x .
  \end{cases}
\end{equation}
Here containment and subtraction count multiplicities.
\end{lem}
\begin{proof}
The centre acts by pullback under $z\mapsto C\sqcup z$
\cite[Proposition~3.6]{Helm}. On each affected unramified line use the monic
polynomial of the unordered coordinates. Then
\[
 P_{C\sqcup z}=P_C P_z,\qquad P_z(0)^{-1}=P_C(0)P_{C\sqcup z}(0)^{-1}.
\]
Monic division recovers the coefficients of $P_z$. Hence the
map on compatible blocks is a closed immersion. Write
$\varphi:A\onto B$ for the map of coordinate rings.
For a $B$-module $L$ one has
\[
 A_{\mathfrak m_x}\otimes_A L\simeq
 \begin{cases}
 0 & \ker\varphi\not\subseteq\mathfrak m_x,\\
 B_{\mathfrak m_y}\otimes_B L & x=C\sqcup y .
 \end{cases}
\]
Indeed in the second case $\varphi(A\setminus\mathfrak m_x)
=B\setminus\mathfrak m_y$. Induction commutes with filtered colimits.
\end{proof}

\subsection{The surviving layer}
In \eqref{kudla} take $\mathcal I_j=\Isom_c(X_j,E^j)$.
In matrix coordinates the two $j$-blocks act by
\[
    ((a,u)f)(x)=c_W(u)f(a^{-1}x\,{}^cu).
\]
Write $U^c(a)=U({}^ca)$ for the conjugate action.

\prelim
\begin{lem}[The surviving index]\label{index}
If $(K_j)_{\cc_\eta}\ne0$, put $k=j$. Then
\begin{equation}\label{only}
   h=2k,\qquad 1\leq k\leq w,\qquad T_{\nd}\simeq V_k,\qquad \eta=1 .
\end{equation}
\end{lem}
\begin{proof}
Lemma~\ref{compare} gives $2j\le h\le n$ and hence $n-j>0$.
By Lemma~\ref{fixed} and \eqref{excess},
\[
  A+n-1+\frac{h-2j}{2}=\lambda_j+\frac{n-j-1}{2}\le A+n-1 .
\]
Hence $2j=h$. At the upper endpoint
$\nu^{A+n-1}=\eta\nu^{A+n-1}$, so $\eta=1$.
The last factor of \eqref{kudla} has top rank. Apply Lemma~\ref{torsor}.
\end{proof}

\prelim
\begin{prop}[Localised coefficient]\label{layer}
For every smooth $M$, $(\B_T\T M)_{\cc_\eta}=0$ unless
\eqref{only} holds. In that case $n\geq2k$ and
\begin{equation}\label{survive}
 (\B_T\T M)_{\cc_1}\simeq
 \left(\nu^{\gamma+k/2}|_{\GL_{n-k}}\times
           (U_k(M)_{B_k})^c\right)\otimes\Om_{V_k}.
\end{equation}
The $G_k$-space in $U_k(M)$ is retained. The residual Heisenberg
action and the isometries of $T_0$ act as in \eqref{inttop}.
\end{prop}
\begin{proof}
Exactness and commutation with source coinvariants give
\begin{equation}\label{order}
 (\B_T\T M)_{\cc_\eta}=\big((\B_T\omega)_{\cc_\eta}\otimes M\big)_G .
\end{equation}
Only $K_k$ can survive by Lemma~\ref{index}. In this layer use
\eqref{diag} and \eqref{inttop} for $(V_k,W')$. For the regular
factor, Lemma~\ref{regular} in right coordinates reads
\[
 [f\otimes v]\longmapsto\int_{\GL_k}f(x)U_k(M)({}^cx)v\dd x
 \quad\text{in }U_k(M)^c .
\]
The two supports satisfy
\begin{align}
 \lambda_k&=\gamma+k/2,\quad
 \scusp(\nu^{\lambda_k}|_{\GL_{n-k}})=[A+k,A+n-1],\nonumber\\
 \cc_1\smallsetminus[A+k,A+n-1]&=[A,A+k-1]=B_k .\label{interval}
\end{align}
Thus Lemma~\ref{fixed} gives \eqref{survive}, with the residual actions
of \eqref{inttop}.
\end{proof}
\subsection{Submodules and quotients}
\prelim
\begin{lem}[Opposite parabolics]\label{opposite}
Under \eqref{only} one has
\begin{align}
 \Hom_{\GL_n}(\nu^\gamma,\B_T\T M)&=0,\label{sub}\\
 (\B_T\T M)_{\GL_n,\nu^\gamma}
          &\simeq\Om_{V_k}\otimes\D_k M .\label{quot}
\end{align}
In \eqref{quot}, removing the oscillator and the isometry splitting
as in \eqref{topfun} leaves the stated $G_k$-action on $\D_k M$.
\end{lem}
\begin{proof}
Localise at $\cc_1$ by Lemma~\ref{locchar}. Put $p=n-k$,
$P=P_{p,k}$, $\sigma=\nu^{\gamma+k/2}|_{\GL_p}$ and
$U=(U_k(M)_{B_k})^c$. In \eqref{survive} the induced factor
is $\sigma\times U$. One has
\begin{align}
 R_P(\nu^\gamma)&=\nu^{\gamma-k/2}\bo\nu^{\gamma+p/2},\nonumber\\
 R_{\bar P}(\nu^\gamma)&=\sigma\bo\nu^{-\alpha_k},
                   &\gamma-p/2&=-\alpha_k .\label{adj}
\end{align}
An embedded $\nu^\gamma$ survives localisation. Reciprocity would
force $\gamma-k/2=\gamma+k/2$, contradicting $k>0$.

For a trivial multiplicity space $L$, Bernstein's second adjointness
\cite{BK}, \cite[Theorem~8.15]{FP} gives
\[
 \Hom_{\GL_n}(\sigma\times U,\nu^\gamma\otimes L)
 \simeq\Hom_{\GL_k}(U,\nu^{-\alpha_k}\otimes L)
 \simeq\Hom_\C(\D_k M,L).
\]
Use $\nu^c=\nu$, Lemma~\ref{locchar} and \eqref{interval}.
Restore the oscillator factor in \eqref{survive}.
\end{proof}

\prelim
\begin{lem}[Lower rank]\label{lower}
Let $0\ne S$ be a subquotient of $\T M$ and suppose
$S_T\ne0$, $\rk T=\rankZ S=e<d$. For $k=(d-e)/2$ one has
\begin{align}
 &k\in\{1,\ldots,w\},\qquad T_{\nd}\simeq V_k,\qquad
     U_k(M)_{B_k}\ne0,\label{lowA}\\
 &\B_T S\big|_{\GL_n}\simeq(\nu^\gamma)^{\oplus I},
                                                  \qquad I\ne\varnothing .\label{lowB}
\end{align}
Such an $S$ cannot embed in $\T M$. If $\T M\onto S$ then
$\D_k M\ne0$. If $M$ has finite length then $B_k\in\scusp_k(M)$.
\end{lem}
\begin{proof}
For orthogonal $H$, $T$ is alternating and $d$ is even, so $n\geq2$.
Each character in Lemma~\ref{max} survives localisation at its point.
Exactness and Proposition~\ref{layer} give \eqref{lowA}--\eqref{lowB}.
An embedding contradicts \eqref{sub}. A surjection gives
\[
             \Om_{V_k}\otimes\D_k M\onto\B_T S
\]
by \eqref{quot}. For finite length, localisation selects precisely
the constituents with the given cuspidal support.
\end{proof}

\subsection{Full faithfulness}\label{s:projective}
\prelim
\begin{lem}[Detection at the top rank]\label{detect}
For a subquotient $X$ of $\T M$,
\[
 \F X\ne0\iff\rankZ X=d .
\]
In particular, $0\ne X\subseteq\T M$ implies $\F X\ne0$.
\end{lem}
\begin{proof}
By \eqref{gram} and exactness, the only possible rank-$d$ orbit
is that of $T_{\nd}\simeq V$ (Lemma~\ref{torsor}).
On this orbit \eqref{svn} gives $\F X\ne0$ exactly when $X_T\ne0$.
For $0\ne X\subseteq\T M$, choose a maximal rank fibre by
Lemma~\ref{fibres}. If its rank were smaller than $d$,
Lemma~\ref{lower} would exclude the inclusion.
\end{proof}

Write $\alpha_M:\F\T M\xrightarrow{\sim}M$ for the natural
isomorphism of Lemma~\ref{torsor}. From now on identify $\F\T M$
with $M$ via $\alpha_M$. The functor $\T$ is exact by \eqref{threx}.

\prelim
\begin{lem}[Submodules of a full lift]\label{subobject}
Let $A\subseteq\T M$ and $U\subseteq M$. Then
\begin{equation}\label{containment}
 A\subseteq\T U\quad\Longleftrightarrow\quad\F A\subseteq U .
\end{equation}
For $B\subseteq\T(\F A)$ one has
\[
 \F(A\cap B)=\F B,\qquad B\ne0\ \Longrightarrow\ A\cap B\ne0 .
\]
In particular $\soc A=\soc\T(\F A)$ inside $\T M$.
\end{lem}
\begin{proof}
For $f:A\to\T M\to\T(M/U)$, exactness and Lemma~\ref{detect} give
\[
 f=0\iff\F(\im f)=0\iff\F f=0
        \iff\F A\subseteq U .
\]
Take $U=\F A$. For $B\subseteq\T U$, exactness gives
$\F(A\cap B)=U\cap\F B=\F B$. Apply Lemma~\ref{detect} to $B$.
Each simple $B$ therefore lies in $A$.
\end{proof}

\prelim
\begin{lem}[Comparison on a quotient]\label{kernels}
Let $\lambda:U\to V'$ be a natural transformation of contravariant
left exact functors to vector spaces. For $0\to B\to A\to X\to0$ exact,
\[
 \lambda_A\text{ bijective},\quad\lambda_B\text{ injective}
       \quad\Longrightarrow\quad\lambda_X\text{ bijective}.
\]
\end{lem}
\begin{proof}
Write $u:U(A)\to U(B)$ and $v:V'(A)\to V'(B)$. Then
\[
 \lambda_A^{-1}(\ker v)=\ker(\lambda_B u)=\ker u .
\]
Left exactness identifies the restriction with $\lambda_X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} and completion of Theorem~\ref{threshold}]
For $A\subseteq\T M$, Lemma~\ref{detect} applied to $\im f$
gives $\F f=0\Rightarrow f=0$ for $f:A\to\T N$.
By Lemma~\ref{subobject} the inverse in \eqref{subhom} is
\[
 g\longmapsto
 \bigl(A\lhook\joinrel\longrightarrow\T(\F A)
           \xrightarrow{\ \T g\ }\T N\bigr).
\]
For $B\subseteq A$ apply Lemma~\ref{kernels} to $A/B$ with
\[
 U=\Hom_H(-,\T N),\qquad V'=\Hom_G(\F(-),N),\qquad \lambda(f)=\F f
\]
under $\F\T N\simeq N$. Both functors are left exact since $\F$ is exact.
Taking $A=\T M$ and $B=0$ gives full faithfulness.
Lemma~\ref{detect} gives \eqref{detection}, and
$\F_*\T_*=\id$ on Yoneda extensions by exactness.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{soc}]
If $S\subseteq\T M$ is simple, $\F S\ne0$. For $0\ne U\subseteq\F S$,
\[
 \F(S\cap\T U)=\F S\cap U=U
 \quad\Longrightarrow\quad S\cap\T U=S
 \quad\Longrightarrow\quad U=\F S .
\]
Conversely, for simple $U$, exactness and Lemma~\ref{detect} give
\[
 1=\len U=\sum_L[\T U:L]\len\F L .
\]
Thus the finite-length module $\T U$ has a unique rank-$d$ factor,
of multiplicity one. Every simple submodule has this rank.
Lemma~\ref{subobject} now gives the two inverse assignments.
For $U=\pi^\vee$, a rank-$d$ head forces the kernel of the head
map to have zero recovery, hence to vanish. This proves \eqref{equiv}.
\end{proof}

\subsection{The coefficient before taking a character quotient}
Fix $1\le k\le w$. Choose $T$ of rank $e=d-2k$ with
$(Y_0^\flat,T_0)\simeq V_k$ and put $n=r-e$.
With $\gamma$ and $\cc_1$ as in \eqref{BT} and \eqref{point}, set
\begin{equation}\label{whole}
 \mathcal E_k(S)=\Hom_{\Heis_0}
     \big(\Om_{V_k},(\B_T S)_{\cc_1}\big).
\end{equation}
Use \eqref{topfun} for the $G_k$-action. By Lemma~\ref{levsign}
the lifts on $D$ and $Y_0$ commute and the twist in \eqref{BT}
makes the $\GL_n$-action linear.

\prelim
\begin{lem}[Rank and the localised coefficient]\label{rankcoef}
The functor $\mathcal E_k$ is exact. For every smooth $S$ one has
\[
 S_T\onto\B_T S\quad\text{naturally on vector spaces},\qquad
 \rankZ S<e\ \Longrightarrow\ \mathcal E_k(S)=0 .
\]
If $S$ is a simple constituent of $\T M$ of rank $e$, then
\begin{equation}\label{coefcases}
 \mathcal E_k(S)\simeq\nu^\gamma\bo L_{k,S},
                  \qquad 0\ne L_{k,S}\in\R(G_k).
\end{equation}
\end{lem}
\begin{proof}
Since $Z_\times Z_D\subseteq N_D$ and $\psi_T|_{Z_0}=\psi_{T_0}$,
\[
 S\onto S_T\onto(S_{N_D})_{Z_0,\psi_{T_0}} .
\]
The last space underlies $\B_T S$, so $\rankZ S<e$ implies
$\mathcal E_k(S)=0$. Exactness follows from \eqref{BT},
localisation and \eqref{svn} at the prescribed central character.

If $\rankZ S=e$, then \eqref{lowA} and equality of radical dimensions
put all maximal forms for $S$ in the orbit of $T$. By \eqref{lowB},
\[
 S_T\ne0\quad\Longrightarrow\quad
 0\ne\B_T S=(\B_T S)_{\cc_1},\qquad
 \GL_n\text{ acts by }\nu^\gamma .
\]
Apply \eqref{svn}.
\end{proof}

\section{Evaluation and the rank of the head}\label{s:eval}
Fix $1\leq k\leq w$, $X=X_k$, $P=P_k$ and $e=d-2k$.
Choose $T$ of rank $e$ with $(Y_0^\flat,T_0)\simeq V_k$,
$\rad T=D^\flat$. Write $C'_T=\{u:Y^\flat\to V_k:u^*u=T\}$.

We use the following maps.
\[
 \F_k S\overset{\rho_S}{\longrightarrow}\mathcal C_k S,\qquad
 \mathcal C_k\T_k N\overset{\varepsilon_N}{\longrightarrow}N,\qquad
 \T M\overset{\mathcal J_M}{\longrightarrow}\T_k\D_k M .
\]
We construct $\mathcal J_M$ first. Surjectivity on the $T$-fibre
will suffice to invert $\varepsilon_{\D_k M}\mathcal C_k(\mathcal J_M)$.

\subsection{The open set in the Gram fibre}
\prelim
\begin{lem}[Local coordinates]\label{open}
The maximum of $\rk x$ on $C_T$ is $d-k$. On this open set,
$x\mapsto(\im x)^\perp$ is a map to $P\backslash G$,
where $Pg\leftrightarrow g^{-1}X$. In a local section $\dot g\mapsto g$
its coordinates are
\begin{equation}\label{chart}
 x=g^{-1}(u+B),\qquad u\in C'_T,\quad
 B\in\Hom_E(Y^\flat,X),\qquad B(D^\flat)=X .
\end{equation}
\end{lem}
\begin{proof}
For $L=\im x$ and $a=\dim\rad L$,
\[
 \dim L=e+a,\qquad a\leq d-e-a,\qquad
 \rk x=d-k\ \Longleftrightarrow\ L^\perp=\rad L,\ \dim L^\perp=k.
\]
In the equality case $gL=X^\perp=V_k\oplus X$.
Project $gx$ to the two summands. Since $u^*u=T$ and
$\rk T=\dim V_k$, $u$ is onto and $\ker u=D^\flat$. Thus
\[
 (u+B)(\ker u)=\im(u+B)\cap X=B(D^\flat),\qquad
 \im(u+B)=X^\perp\iff B(D^\flat)=X .
\]
Such $B$ exist since $\dim D=r-e\geq2k$.
Constant rank gives continuity of the inverse. Use sections on
translates of the opposite cell.
\end{proof}

\prelim
\begin{lem}[Evaluation in two models]\label{polar}
Let $R:\omega\to\omega_{V_k,W}$ be evaluation at zero in
$W\otimes X^*$. It is $H\times G_k$-equivariant, invariant under
$\operatorname{rad}_u P$, with $\GL(X)$-character $c_W\nu^{m/2}$.
In the target model \eqref{model}, write $x=B+u+C$ with values in
$X,V_k,X^*$, respectively. Fix Haar measure $\dd B$ on
$\mathcal A=\Hom_E(Y^\flat,X)$. Normalise the change of model so that
\begin{equation}\label{fourier}
 (R\Phi)(u)=\int_{\Hom_E(Y^\flat,X)}
                R_{\an}\Phi(B+u+0)\dd B .
\end{equation}
\end{lem}
\begin{proof}
Use Lemma~\ref{hyper} and the zero orbit in \cite[Lemma~5.1]{AG}.
In the mixed models of \cite[\S3.1]{CZA}, extend $\psi$ trivially
on both Lagrangians. The shift in \cite[Proposition~2.5 and
Remark~2.6]{Trias} is then zero. At the origin we get
\[
\begin{array}{c|l}
 Y^*\otimes X^*& C=0\\
 Y\otimes X^*& \text{partial Fourier transform in }B\text{ at }0\\
 \Wzero\otimes X^*& R_{\an}:\Om_V\onto\Om_{V_k}\text{ by evaluation at }0 .
\end{array}
\]
The phase at zero is $1$. The single scalar in the comparison of
models is absorbed in the chosen intertwiner. To check the target
Levi action directly, put $B'=Ba^\flat$, $a\in\GL(Y)$. Then
\[
 \dd B'=\nu(a)^k\dd B,\qquad
 c_V(a)\nu(a)^{d/2}\nu(a)^{-k}
       =c_{V_k}(a)\nu(a)^{(d-2k)/2}
\]
by Lemma~\ref{hyper}, using the same lift on both sides.
\end{proof}

\subsection{A universal evaluation map}
Write $[v]_k$ for the class of $v\in M$ in $\D_k M$.

\prelim
\begin{lem}[Descent of evaluation]\label{density}
There is a natural $H$-map $\mathcal J_M:\T M\to\T_k\D_k M$ given by
\begin{equation}\label{integral}
 \mathcal J_M[\Phi\otimes v]=I_P(F_{\Phi,v}),\qquad
 F_{\Phi,v}(g)=[R\omega(g)\Phi\otimes[gv]_k] .
\end{equation}
For $q:\D_k M\to N$ put $I(q)=\T_k(q)\mathcal J_M$.
\end{lem}
\begin{proof}
Write $p=(a,h)n$ on the product Levi, $n\in\operatorname{rad}_u P$.
By Lemma~\ref{polar} and \eqref{der},
\[
\begin{aligned}
 R\omega(pg)\Phi&=c_W(a)\nu(a)^{m/2}\omega_{V_k,W}(h)R\omega(g)\Phi,\\
 [pgv]_k&=c_W(a)^{-1}\nu(a)^{-\alpha_k}\delta_P(p)^{1/2}
                      (\D_k M)(h)[gv]_k .
\end{aligned}
\]
In the diagonal $G_k$-coinvariants the two $h$-actions disappear.
The signs cancel by Lemma~\ref{levsign}, and
\[
 \tfrac m2-\alpha_k=\tfrac{d-k-\eps}{2}
 \quad\Longrightarrow\quad F_{\Phi,v}(pg)=\delta_P(p)F_{\Phi,v}(g).
\]
Right invariance in Lemma~\ref{quotdensity} gives descent.
Both $H$ and maps of $M$ commute with $I_P$.
\end{proof}

Put $Q=P\backslash G$ and
$\mathcal A^\circ=\{B\in\mathcal A:B(D^\flat)=X\}$. Use a section $s:Q\to G$ with $s(P)=1$, continuous on each
member of a finite clopen partition subordinate to the charts
of Lemma~\ref{open}.
For $q\in Q$, $B\in\mathcal A$ and $u\in C'_T$ put
\[
             x(q,B,u)=s(q)^{-1}(u+B)\in C_T .
\]

\prelim
\begin{lem}[Tests in a local section]\label{localtest}
Let $O\subseteq Q$ and $\mathcal P\subseteq\mathcal A^\circ$
be compact open, with $O$ in the section chart. For each
$f\in\Sch(C'_T,\Om_{V_k})$ there exists $\Phi\in\omega$ with
\begin{equation}\label{testfunction}
 R_{\an}\Om_V(s(q))\Phi(x(q,B,u))
     =\one_O(q)\one_{\mathcal P}(B)f(u)
\end{equation}
for all $(q,B,u)\in Q\times\mathcal A\times C'_T$.
\end{lem}
\begin{proof}
Lift the finitely many values of $f$ along $R_{\an}$, taking
$0$ to $0$. Denote this lift by $\widetilde f$. On the chart put
\[
 \Phi(x(q,B,u))=\Om_V(s(q))^{-1}\widetilde f(u)
       \qquad(q\in O,\ B\in\mathcal P).
\]
This function is locally constant and its support is the compact
image of $O\times\mathcal P\times\supp f$. Extend by zero on $C_T$,
then to the ambient space by \cite[p.~464, \S5.11]{BZ}.
By the projection in Lemma~\ref{open}, for $B\notin\mathcal A^\circ$,
\[
 \rk x(q,B,u)=e+\dim B(D^\flat)<e+k=d-k .
\]
Thus $x(q,B,u)$ lies outside the support.
For $B\in\mathcal A^\circ$, uniqueness in \eqref{chart} gives
\eqref{testfunction} on every chart.
\end{proof}

\prelim
\begin{lem}[Surjectivity on the fibre]\label{opentest}
For every smooth $M$ the map
\[
   (\mathcal J_M)_T:(\T M)_T\longrightarrow(\T_k\D_k M)_T
\]
is onto.
\end{lem}
\begin{proof}
By \eqref{gram} take a spanning vector $[f\otimes[v]_k]$ of the target.
Choose $P\in O$ so small that $s(q)v=v$ on $O$, and take
$\mathcal P\ne\varnothing$ by Lemma~\ref{open}.
For $\Phi$ in Lemma~\ref{localtest}, \eqref{model}, \eqref{fourier}
and \eqref{integral} give
\[
 \begin{aligned}
 (\mathcal J_M)_T[\Phi\otimes v]
 &=\int_O\!\int_{\mathcal P}[f\otimes[s(q)v]_k]\dd B\,\dd\mu_s(q)\\
 &=\mu_s(O)\operatorname{vol}_{\dd B}(\mathcal P)[f\otimes[v]_k].
 \end{aligned}
\]
Both volumes are positive. Formula~\eqref{sectionlaw} gives the
same integral in any section.
\end{proof}

\subsection{Recovering a morphism from one coefficient}
Put $n=r-e\ge2k$. In \eqref{topfun} use $V_k$ in place of $V$
and the fixed identification $T_0\simeq V_k$. Define
\begin{equation}\label{multiplicity}
 \mathcal C_k S
 =\Hom_{\Heis_0}\big(\Om_{V_k},(\B_T S)_{\GL_n,\nu^\gamma}\big).
\end{equation}
Here $\Heis_0$ is the Heisenberg group for $V_k\otimes\Wzero$.
Write $\F_k$ for \eqref{topfun} with $V_k$ in place of $V$.
Use the same $G_k$-action for $\mathcal C_k$. Denote recovery
\eqref{inttop} on this smaller space by
$\alpha^{(k)}_N:\F_k\T_kN\xrightarrow{\sim}N$.
At $k=0$ our convention is $\mathcal C_0=\F_0=\F$.

\prelim
\begin{lem}[The two coefficients]\label{coeffs}
The functor $\mathcal C_k$ is right exact and preserves direct sums.
For $M\in\R(G)$, $N\in\R(G_k)$ one has
\[
 \mathcal C_k\T M\simeq\D_k M,\qquad
 \B_T\T_k N\simeq\nu^\gamma\bo(\Om_{V_k}\otimes N).
\]
\end{lem}
\begin{proof}
Character coinvariants are left adjoint to $L\mapsto\chi\otimes L$.
Apply \eqref{BT} and \eqref{svn}, using cyclicity of $\Om_{V_k}$.
The first isomorphism follows from \eqref{quot} with $d-e=2k$.

For $u\in C'_T$, $u(D^\flat)=0$. Thus on $(\T_k N)_T$ the
unnormalised action of $\GL_n$ is $c_{V_k}\nu^{e/2}$.
By Lemmas~\ref{remove} and \ref{torsor} this fibre computes
$\B_T\T_k N$ after the twist
\begin{equation}\label{targettop}
       c_V^{-1}\delta_{Q_D}^{-1/2}c_{V_k}\nu^{e/2}
          =\nu^\gamma
\end{equation}
by Lemma~\ref{hyper}. Here $n\ge2k\ge2$ and $N=0$ is immediate.
\end{proof}

\prelim
\begin{lem}[Comparison of coefficients]\label{reverse}
There is a natural quotient $\rho_S:\F_k S\onto\mathcal C_k S$,
invertible for $S=\T_k N$. Put
\[
 \varepsilon_N=\alpha^{(k)}_N\rho_{\T_k N}^{-1},\qquad
 \Psi_{S,N}(f)=\varepsilon_N\,\mathcal C_k(f)
        \quad(f:S\to\T_k N).
\]
Then $\Psi_{S,N}$ is injective and
\begin{equation}\label{readmap}
       \Psi_{S,N}(f)\rho_S=\alpha^{(k)}_N\F_k(f).
\end{equation}
\end{lem}
\begin{proof}
Apply \eqref{svn} to the natural quotients
\[
 S_T\onto\B_T S\onto(\B_T S)_{\GL_n,\nu^\gamma}
\]
of Lemma~\ref{rankcoef}. The $G_k$-actions agree by
Lemmas~\ref{levsign} and \ref{hyper}. For $S=\T_kN$ both arrows
are invertible by Lemmas~\ref{remove} and \ref{coeffs}.
Now $\mathcal C_k(f)\rho_S=\rho_{\T_kN}\F_k(f)$ gives \eqref{readmap}.
If $\Psi_{S,N}(f)=0$, then $\F_k(\im f)=0$. Lemma~\ref{detect}
inside $\T_k N$ gives $f=0$.
\end{proof}

By Lemma~\ref{density} we have a natural map
\begin{equation}\label{beta}
 \beta_M=\varepsilon_{\D_k M}\,\mathcal C_k(\mathcal J_M):
             \mathcal C_k\T M\longrightarrow\D_k M .
\end{equation}

\prelim
\begin{lem}[Comparison on finitely generated modules]\label{jacgen}
If $M$ is finitely generated, $D=\D_k M$ is noetherian and
$\beta_M:\mathcal C_k\T M\to D$ is an isomorphism.
\end{lem}
\begin{proof}
For full orthogonal groups restrict first to the special group
of index at most two. By \cite[\S5.2 and Theorem~7.15]{FP},
\[
 R_{P_k}M\text{ finitely generated}
 \ \Longrightarrow\ D\text{ finitely generated over }G_k
 \ \Longrightarrow\ D\text{ noetherian}.
\]
The first implication uses the scalar action of the first block on $D$.

By Lemma~\ref{opentest}, \eqref{svn} and \eqref{readmap},
\[
 (\mathcal J_M)_T\text{ onto}
 \ \Longrightarrow\ \beta_M\rho_{\T M}
     =\alpha^{(k)}_D\F_k(\mathcal J_M)\text{ onto}
 \ \Longrightarrow\ \beta_M\text{ onto}.
\]
Choose any $u:D\xrightarrow{\sim}\mathcal C_k\T M$ by
Lemma~\ref{coeffs}. Thus $a=\beta_M u$ is a surjective endomorphism.
For some $b\ge0$,
\[
 \ker a^{b+1}=\ker a^b
 \quad\Longrightarrow\quad
 \ker a=a^b(\ker a^{b+1})=0 .\qedhere
\]
\end{proof}

\prelim
\begin{cor}\label{betaiso}
For every $M\in\R(G)$, $\beta_M$ is an isomorphism.
\end{cor}
\begin{proof}
Write $M=\varinjlim_\lambda M_\lambda$ over its finitely generated
submodules. By Lemma~\ref{coeffs} and the quotient formulas, both
functors preserve sums and cokernels, hence colimits. Naturality gives
\[
 \beta_M=\varinjlim_\lambda\beta_{M_\lambda},\qquad
 \beta_M^{-1}=\varinjlim_\lambda\beta_{M_\lambda}^{-1}
\]
by Lemma~\ref{jacgen}. No compatibility of the choices $u$ is needed.
\end{proof}

\subsection{Morphisms from quotients of full lifts}
From here on $X$ denotes an $H$-module. Allow $k=0$, with $\rho=\id$, $\varepsilon=\alpha$,
$\beta_M=\alpha_M$ and $\mathcal J_M=\id_{\T M}$.
Then \eqref{readmap} holds by definition and $\Psi_{S,N}$ is
injective for all $S$ by Lemma~\ref{detect} applied to $\im f$.

\begin{proof}[Proof of \eqref{cross}]
For $k=0$ apply Theorem~\ref{main}. For $k>0$ naturality gives
\[
 \Psi_{\T M,N}\big(\T_k(q)\mathcal J_M\big)
   =q\,\varepsilon_{\D_k M}\mathcal C_k(\mathcal J_M)=q\,\beta_M .
\]
By Lemma~\ref{reverse} and Corollary~\ref{betaiso}, the inverse is
\begin{equation}\label{inverse}
                   q_f=\Psi_{\T M,N}(f)\,\beta_M^{-1}.
\end{equation}
All maps are natural in $M$ and $N$.
\end{proof}

\parhead{Choice of measures}
Fix the models for $k>0$. Scaling \eqref{inttop} for $V_k$ by
$a\in\C^\times$ and \eqref{integral} by $z\in\C^\times$ fixes $\rho$.
By \eqref{beta} and \eqref{inverse},
\[
 (\varepsilon,\Psi,\beta,I,q_f)
    \longmapsto (a\varepsilon,a\Psi,az\beta,zI,z^{-1}q_f).
\]

\prelim
\begin{prop}[Descent to a quotient]\label{descend}
For any quotient $\T M\onto X$ and every $N\in\R(G_k)$,
\begin{equation}\label{quotadj}
 \Psi_{X,N}:\Hom_H(X,\T_k N)\xrightarrow{\sim}
                      \Hom_{G_k}(\mathcal C_k X,N).
\end{equation}
This isomorphism is natural and independent of the presentation of $X$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{kernels} to $\T M\onto X$ with
\[
 U=\Hom_H(-,\T_k N),\qquad V'=\Hom_{G_k}(\mathcal C_k(-),N),
 \qquad \lambda=\Psi_{-,N}.
\]
Right exactness of $\mathcal C_k$ gives left exactness of $V'$.
The map on $\T M$ is bijective by \eqref{inverse} for $k>0$ and
\eqref{subhom} for $k=0$. On the kernel it is injective by
\eqref{readmap} and Lemma~\ref{detect}. The transformation is intrinsic to $X$.
\end{proof}

\prelim
\begin{lem}[Image of a morphism]\label{rankcoker}
Let $f:S\to\T_k N$ be any morphism. Put $J=\im f$,
$B=\im\Psi_{S,N}(f)$ and $e=d-2k$. Then
\begin{equation}\label{readimage}
 \F_k J=B,\qquad \F_k(\T_k N/J)=N/B,\qquad
 J\subseteq\T_k B,\qquad \soc J=\soc\T_k B .
\end{equation}
In particular $\rankZ(\T_k B/J)<e$.
\end{lem}
\begin{proof}
The image of $\Psi_{S,N}(f)\rho_S$ is $B$ since $\rho_S$ is onto.
Use \eqref{readmap} and exactness. Apply Lemma~\ref{subobject}
inside $\T_k N$, then Lemma~\ref{detect} to $\T_k B/J$.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{homiso}]
For $f=I(q)$, \eqref{inverse} gives $B=\im(q\beta_M)=\im q$.
Thus \eqref{readimage} gives \eqref{imageformula} and
\[
            \rankZ(\T_k N/J)<e\iff q\text{ is onto}.
\]
If $V_k=0$, Lemma~\ref{fibres} gives $\T_k B=J$.
\end{proof}

\subsection{The least rank in the head}
Let $M$ have finite length and let $\T M\onto X\ne0$.
Exactness of $\T$ and finite length for simple inputs give
$\len X<\infty$. For $k>0$ use Corollary~\ref{betaiso}, the quotients
\[
 U_k(M)\onto\xi_k\bo\D_k M\onto\xi_k\bo\mathcal C_k X
\]
and \cite[Corollary~6.12]{FP}, restricting at finite index in the
orthogonal case. Thus every $\mathcal C_k X$ has finite length.

\prelim
\begin{lem}[The coefficient of a simple quotient]\label{headbound}
Let $S$ be a simple quotient of $X$. There is a unique $j$ such that
$\mathcal C_j S\ne0$. Moreover
\[
 \rankZ S=d-2j,\qquad \mathcal C_j S\in\Irr G_j,\qquad
 S\simeq\Sigma_j(\mathcal C_j S).
\]
\end{lem}
\begin{proof}
At rank $d$ take $j=0$ by Lemma~\ref{detect}. At smaller rank
Lemma~\ref{lower} gives $\rankZ S=d-2j$. All maximal forms with
nonzero fibre are conjugate to the form for $V_j$. For this $T$,
$\B_T S$ is a nonzero sum of copies of $\nu^\gamma$ on $\GL_n$.
Thus $\mathcal C_j S\ne0$ by \eqref{svn}.

For any $i$ with $\mathcal C_i S\ne0$, choose a simple quotient
$\mathcal C_i S\onto N$. By \eqref{quotadj} and Corollary~\ref{soc},
\[
 S\into\T_i N\quad\Longrightarrow\quad
 S\simeq\Sigma_i(N),\qquad \rankZ S=d-2i .
\]
Hence $i=j$. Since $0\ne\F_j S\subseteq N$ and
$\F_j S\onto\mathcal C_j S\ne0$, both maps are isomorphisms.
\end{proof}

\prelim
\begin{lem}[Maps at the last index]\label{simpleimage}
Put $t=\max\{k:\mathcal C_k X\ne0\}$ and $e=d-2t$.
Every simple quotient of $X$ has rank at least $e$. For $N\in\Irr G_t$,
each nonzero map $X\to\T_t N$ has image $\Sigma_t(N)$.
\end{lem}
\begin{proof}
For a simple quotient $S$ with index $j$ in Lemma~\ref{headbound},
$\mathcal C_j X\onto\mathcal C_j S\ne0$. This gives existence of
$t$ and $j\le t$. Let $J\ne0$ be the given image and $J\onto S$
a simple quotient. By \eqref{gram} and Lemma~\ref{detect},
\[
 e\le\rankZ S\le e,\qquad
 N\supseteq\F_t J\onto\F_t S\ne0 .
\]
Since $N$ is simple, $\F_t\ker(J\to S)=0$. This kernel lies in
$\T_t N$, hence vanishes by Lemma~\ref{detect}.
Now $J=\Sigma_t(N)$ by Corollary~\ref{soc}.
\end{proof}

\prelim
\begin{prop}[The least rank in a quotient]\label{last}
With $X,t,e$ as above, the least rank in $\hd X$ is $e$ and
\begin{equation}\label{leasthead}
              (\hd X)_{[e]}\simeq\soc\T_t(\hd\mathcal C_t X).
\end{equation}
\end{prop}
\begin{proof}
For each $N\in\Irr G_t$, \eqref{quotadj} and Lemma~\ref{simpleimage} give
\[
 \begin{aligned}
 [\hd\mathcal C_t X:N]
 &=\dim\Hom_H(X,\T_tN)\\
 &=\dim\Hom_H(\hd X,\Sigma_t(N))
   =[\hd X:\Sigma_t(N)].
 \end{aligned}
\]
Some multiplicity is positive. Lemma~\ref{headbound} accounts for
every rank-$e$ summand, and $\F_t\Sigma_t(N)\simeq N$ distinguishes
the labels. Sum with multiplicity.
\end{proof}

\begin{proof}[Proof of \eqref{introhead} and the rank assertion of Theorem~\ref{test}]
Take $X=\T M$ and use $\mathcal C_k X\simeq\D_k M$.
For $M=\pi^\vee$, $\hd X=\theta(\pi)$ is simple, so \eqref{leasthead}
gives \eqref{rankformula} and simplicity of $\hd\D_t M$.
\end{proof}

\subsection{The rank retained by evaluation}
Fix $1\le k\le w$ and $e=d-2k$. We return to $M$ of finite length.
Write $\mathcal J_M$ for evaluation at this $k$.

\prelim
\begin{lem}[Simple factors at the target rank]\label{targetcounts}
For $N\in\Irr G_k$ and $B\in\R_{\fl}(G_k)$,
\begin{align*}
 \mathcal E_k(\Sigma_k(N))&\simeq\nu^\gamma\bo N,\\
 [\T_k B:\Sigma_k(N)]&=[B:N],\qquad
 \mu_e(\T_k B)=\len B .
\end{align*}
\end{lem}
\begin{proof}
By Corollary~\ref{soc} for $V_k$, all factors of
$\T_k N/\Sigma_k(N)$ have rank $<e$. Lemma~\ref{rankcoef},
Lemma~\ref{coeffs} and \eqref{svn} give
\[
 \mathcal E_k(\Sigma_k(N))\simeq
 \mathcal E_k(\T_k N)\simeq\nu^\gamma\bo N .
\]
Thus $\Sigma_k(N)$ determines $N$. Apply the exact functor
$\T_k$ to a composition series of $B$ and count the unique
rank-$e$ factor of each lifted term.
\end{proof}

\prelim
\begin{lem}[The lower multiplicities]\label{evalcounts}
Let $M$ have finite length and $A=\ker\mathcal J_M$.
For $N\in\Irr G_k$,
\begin{equation}\label{kernelcounts}
 \begin{aligned}
 m_k(M)-\len\D_k M&=\mu_e(A),\\
 [\T M:\Sigma_k(N)]-[\D_k M:N]&=[A:\Sigma_k(N)] .
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
By \eqref{imageformula} for $q=\id_{\D_k M}$
and \eqref{germs},
\[
 [\T M:S]-[A:S]=[\im\mathcal J_M:S]=[\T_k\D_k M:S]
                           \qquad(\rankZ S=e).
\]
Apply Lemma~\ref{targetcounts} with $B=\D_k M$.
\end{proof}

\section{Cuspidal support and irreducibility}\label{s:word}
\subsection{Initial segments}
Recall that $B_k$ is the multiset of $k$ successive powers
$\nu^{-b},\ldots,\nu^{-b-k+1}$. We pass from a constituent of $U_k(M)$
to a quotient of $U_j(M)$, possibly with $j<k$.

\prelim
\begin{lem}[A character in the first block]\label{segment}
If $\tau\in\Irr\GL_k$ and $\scusp(\tau)=B_k$, then
\[
 \exists\,j\in\{1,\ldots,k\},\quad
 \exists\,\tau'\in\Irr\GL_{k-j},\qquad
 \tau\into\nu^{-\alpha_j}|_{\GL_j}\times\tau'.
\]
\end{lem}
\begin{proof}
Each letter of $B_k$ occurs once. Hence the segments partition
$[-b-k+1,-b]$. The unique segment containing $-b$ has the form
\[
 \Delta_1=[-b-j+1,-b],\qquad
 1\le j\le k,\qquad Z(\Delta_1)=\nu^{-\alpha_j}|_{\GL_j}.
\]
Order the segments by decreasing right endpoint. None precedes
a later segment. For the ordered tail $I'$ put $\tau'=\soc I'$
with the trivial tail if $j=k$. By
\cite[\S\S3.1--3.2, 4.1, Theorem~6.1]{Zel},
\[
 0\ne Z(\Delta_1)\times\tau'\subseteq Z(\Delta_1)\times I',
 \qquad \soc(Z(\Delta_1)\times I')=\tau .
\]
Finite length gives the assertion.
\end{proof}

\prelim
\begin{lem}[Support implies a quotient]\label{prefix}
For every finite-length $M$,
\[
        B_k\in\scusp_k(M)\quad\Longrightarrow\quad
              \D_j M\ne0\quad\text{for some }1\leq j\leq k .
\]
\end{lem}
\begin{proof}
Distinct central points split by the Chinese remainder theorem.
Choose a simple quotient $U_k(M)\onto U_k(M)_{B_k}\onto\tau\bo N$.
By reciprocity, Lemma~\ref{segment} and transitivity there is a
nonzero composite
\[
  M\longrightarrow (c_W^{-1}\tau)\rt N
    \into (c_W^{-1}\nu^{-\alpha_j})\rt
                    \big((c_W^{-1}\tau')\rt N\big).
\]
Lemmas~\ref{levsign} and \ref{hyper} identify the two block twists.
Reciprocity gives
\[
 \Hom_{G_j}(\D_j M,(c_W^{-1}\tau')\rt N)\ne0 .\qedhere
\]
\end{proof}

\begin{proof}[Completion of Theorem~\ref{test}]
Take $M=\pi^\vee$ and $S=\theta(\pi)$. By Lemma~\ref{prefix} and \eqref{der},
\[
 \forall k>0,\ B_k\notin\scusp_k(M)
 \quad\Longleftrightarrow\quad t=0
 \quad\Longleftrightarrow\quad\rankZ S=d .
\]
Use \eqref{equiv} for \eqref{criterion} and Lemma~\ref{lower} for
lower-rank constituents. Proposition~\ref{last} gives the head.
\end{proof}

\subsection{Induction from the anisotropic kernel}
Assume $w>0$. For $1\le k\le w$ and $N\in\R(G_k)$ write
\[
  J_k(N)=(c_W^{-1}\nu^{-\alpha_k}|_{\GL_k})\rt N .
\]
Frobenius reciprocity and Theorem~\ref{homiso} give
\begin{equation}\label{indhom}
 \Hom_G(M,J_k(N))\simeq\Hom_{G_k}(\D_k M,N)
                  \simeq\Hom_H(\T M,\T_kN).
\end{equation}

\prelim
\begin{cor}[The last parabolic]\label{bottomind}
For $N\in\Irr G_w$, the socle of $J_w(N)$ is simple.
It is the unique simple $M$ up to isomorphism satisfying
$\theta(M^\vee)\simeq\T_wN$. For this $M$,
\[
  \D_w M\simeq N,\qquad \rankZ\theta(M^\vee)=d-2w .
\]
\end{cor}
\begin{proof}
As $\wi(V_w)=0$, $\T_wN$ is simple by \eqref{criterion}.
For simple $M$, \eqref{indhom} gives
\[
 \Hom_G(M,J_w(N))\simeq\Hom_H(\theta(M^\vee),\T_w N).
\]
The induction is nonzero of finite length by \cite[Corollary~6.8]{FP}
and finite-index restriction in the orthogonal case.
Existence follows. Howe duality \cite{GT} gives uniqueness,
and Schur's lemma gives multiplicity one.
For this $M$, varying $N$ in \eqref{indhom} gives
$\hd\D_w M=N$. Use compactness of $G_w$ and \eqref{rankformula}.
\end{proof}

\subsection{A factor condition for symplectic sources}
Suppose $G=\Sp_d$, $H=\Ogp_{2r}^{\mathrm{split}}$, $r\ge d$.
Thus $c_W=1$. In the notation of \cite[p.~722, Definition~4.1(3)]{CZ}, set
\[
 F_{\rm CZ}(\pi)=
 \{\rho_i:\pi\into\rho_1\times\cdots\times\rho_s\rt\pi_0,\
             \rho_j\text{ supercuspidal},\ \pi_0\text{ simple}\}.
\]

\prelim
\begin{lem}[An ordered list of factors]\label{orderedfactors}
For $\pi\in\Irr G$ and $1\le k\le w$ one has
\begin{align*}
 \D_k(\pi^\vee)\ne0
  &\iff \pi\into (\nu^{-\alpha_k}|_{\GL_k})\rt N
                         \quad\text{for some }N\in\Irr G_k\\
  &\Longrightarrow\quad B_k\subseteq F_{\rm CZ}(\pi).
\end{align*}
In particular $\nu^{-b}\notin F_{\rm CZ}(\pi)$ implies
$\Theta(\pi)=\theta(\pi)$.
\end{lem}
\begin{proof}
Here $c_W=1$ and $E=F$. The covariant MVW involution \cite[p.~91]{MVW} fixes the
general linear inducing character and sends $J_k(N^\vee)$ to
$J_k(N)$ for $N$ simple \cite[\S2.7]{AG}. Thus \eqref{indhom} gives
\[
 \D_k(\pi^\vee)\onto N^\vee
 \ \Longleftrightarrow\ \pi^\vee\into J_k(N^\vee)
 \ \Longleftrightarrow\ \pi\into J_k(N)
\]
for simple $N$. A nonzero $\D_k(\pi^\vee)$ has a simple quotient
by finite length. Normalised Borel reciprocity gives
\begin{equation}\label{factorword}
 \nu^{-\alpha_k}|_{\GL_k}
     \into \nu^{-b-k+1}\times\cdots\times\nu^{-b}.
\end{equation}
Use transitivity and Theorem~\ref{test}.
\end{proof}

\section{Length and the split endpoint}\label{s:end}
\subsection{Counting by rank}
Fix $k,T$ as in \eqref{whole}. We count characters in the full
localised coefficient $\mathcal E_k$. Here exactness is essential. Taking the character quotient in
\eqref{multiplicity} gives only right exactness.
Write $\mathbf t_\chi=\Jac\chi$ for a character $\chi$ of $\GL_s$.

\prelim
\begin{lem}[A Borel multiplicity]\label{borelmulti}
For $\chi=\eta\circ\det$ and $L$ of finite length on $\GL_s$,
\[
 [L:\chi]=[\Jac L:\mathbf t_\chi],\qquad
 \mathbf t_\chi=\mathop{\boxtimes}_{i=0}^{s-1}\eta\nu^{i-(s-1)/2}.
\]
\end{lem}
\begin{proof}
By exactness take $L$ simple. If $\mathbf t_\chi$ occurs,
its generalised weight space is a nonzero direct summand of
the finite-dimensional torus module $\Jac L$. Take a simple
quotient of this summand. Frobenius reciprocity gives
\[
 \Jac L\onto\mathbf t_\chi
 \quad\Longrightarrow\quad L\into i_B(\mathbf t_\chi)
 \quad\Longrightarrow\quad L\simeq\chi .
\]
The last step is \cite[pp.~180--181, \S\S3.1--3.2]{Zel}.
Conversely $\Jac\chi$ has length one.
\end{proof}

\prelim
\begin{lem}[A unique shuffle]\label{shuffle}
Put $e=d-2k$, $n=r-e\ge2k$ and $p=n-k$.
Set $\sigma=\nu^{\gamma+k/2}|_{\GL_p}$. For $\tau\in\Irr\GL_k$,
\begin{equation}\label{single}
 [\sigma\times\tau^c:\nu^\gamma]=[\tau:\xi_k].
\end{equation}
\end{lem}
\begin{proof}
Put $A=\gamma-(n-1)/2=1-b-k$ and
$\mathbf a(i,j)=\boxtimes_{t=i}^j\nu^{A+t}$. Then
\[
 \mathbf t_\sigma=\mathbf a(k,n-1),\qquad
 \mathbf t_{\xi_k}=\mathbf a(0,k-1),\qquad
 \mathbf t_{\nu^\gamma}=\mathbf a(0,n-1).
\]
The characters $\nu^{A+t}$ are distinct. In a contributing shuffle
\cite[2.12]{BZ}, the entry $\nu^{A+t}$ of the fixed block must
occupy position $t+1$ for $k\le t<n$. Hence
\[
 [\Jac(\sigma\times\tau^c):\mathbf t_{\nu^\gamma}]
       =[\Jac\tau^c:\mathbf t_{\xi_k}].
\]
Apply Lemma~\ref{borelmulti} twice and use $\xi_k^c=\xi_k$.
\end{proof}

\prelim
\begin{lem}[The coefficient at a fixed rank]\label{count}
Let $M$ have finite length. For any subquotient $S$ of $\T M$,
$\mathcal E_k(S)$ has finite length over $\GL_n\times G_k$.
For each $N\in\Irr G_k$,
\begin{equation}\label{multid}
 [\mathcal E_k(\T M):\nu^\gamma\bo N]=[U_k(M):\xi_k\bo N].
\end{equation}
\end{lem}
\begin{proof}
With $\sigma$ as in Lemma~\ref{shuffle}, \eqref{survive} and
\eqref{svn} give
\[
 \mathcal E_k(\T M)\simeq\sigma\times (U_k(M)_{B_k})^c ,
\]
where $c$ acts only on $\GL_k$. Filter the finite-length module
$U_k(M)_{B_k}$ by simple factors. The induced filtration has terms
\[
 \tau\bo N'\quad\longmapsto\quad
       (\sigma\times\tau^c)\bo N' .
\]
For exactness and finite length use
\cite[\S5.2, Corollaries~6.8 and 6.12]{FP}, restricting to $G^+$
in the orthogonal case. Apply Lemma~\ref{rankcoef} to pass to $S$.
By \eqref{single} each term contributes
$\mathbf 1_{N'\simeq N}[\tau:\xi_k]$.
Localisation at $B_k=\scusp(\xi_k)$ retains every $\xi_k\bo N$.
\end{proof}

\prelim
\begin{lem}[Equality in the upper bound]\label{defectsum}
Let $S_i$ be the simple factors of $\T M$ with repetitions, for
$M$ of finite length. Put $e=d-2k$, $1\le k\le w$, and
\[
 e_i=\rankZ S_i,\qquad
 a_i=\sum_N[\mathcal E_k(S_i):\nu^\gamma\bo N] .
\]
Then
\begin{equation}\label{defect}
 c_k(M)-m_k(M)=\sum_{e_i=e}(\len L_{k,S_i}-1)+\sum_{e_i>e}a_i .
\end{equation}
Equality $c_k(M)=m_k(M)$ holds exactly when all $L_{k,S_i}$ at
rank $e$ are simple and $a_i=0$ for $e_i>e$.
\end{lem}
\begin{proof}
By exactness, \eqref{multid} and Lemma~\ref{rankcoef},
\[
 c_k(M)=\sum_i a_i,\qquad
 a_i=\begin{cases}
 0 & e_i<e,\\
 \len L_{k,S_i}\ge1 & e_i=e .
 \end{cases}
\]
Subtract $m_k(M)=\#\{i:e_i=e\}$. Each summand in \eqref{defect}
is nonnegative.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lengthbound}]
Equation~\eqref{kernelcounts} gives both lower bounds.
For the upper bounds use Lemma~\ref{defectsum} and, by
Lemma~\ref{targetcounts} and \eqref{multid},
\[
 [\T M:\Sigma_k(N)]
 \le [\mathcal E_k(\T M):\nu^\gamma\bo N]
 = [U_k(M):\xi_k\bo N].
\]
Corollary~\ref{soc} and exactness give $m_0(M)=\len M$.
Sum over the ranks in Theorem~\ref{test}.
\end{proof}

\prelim
\begin{lem}[A single factor below the top rank]\label{singlelow}
Let $M$ have finite length. Suppose $X=\T M$ has exactly one
factor of rank $<d$, counted with multiplicity. If $X\onto Y\ne0$
and $\rankZ Y<d$, then $Y$ is simple and the sequence
\[
                 0\longrightarrow K\longrightarrow X
                    \longrightarrow Y\longrightarrow0
\]
is nonsplit. Moreover $K$ is the unique proper submodule $A$ of
$X$ with $\F A=M$ inside $\F X=M$.
\end{lem}
\begin{proof}
Every factor of $Y$ has rank $<d$ by \eqref{germs}, so $\len Y=1$.
A section contradicts \eqref{detection}. Exactness gives $\F K=M$.

If $A\subsetneq X$ and $\F A=M$, then $\F(X/A)=0$. Thus
$\len(X/A)=1$ by Lemma~\ref{detect}. All factors of $A$ have
rank $d$, so $A\to Y$ vanishes. Now $A\subseteq K$ and
$\len A=\len K$.
\end{proof}

\prelim
\begin{cor}[One extra constituent]\label{oneextra}
Let $M$ have finite length and
$\sum_{k=1}^w c_k(M)=c_j(M)=1$ for some $1\le j\le w$.
Then $N=\D_j M$ is simple, $\len\T M=\len M+1$, and there is a
nonsplit exact sequence
\begin{equation}\label{oneextension}
 0\longrightarrow K\longrightarrow\T M
    \xrightarrow{\ \mathcal J_M\ }\Sigma_j(N)\longrightarrow0 .
\end{equation}
Here $\mathcal J_M$ is corestricted to its image in $\T_j N$.
The kernel is as in Lemma~\ref{singlelow}. For simple $M$,
$K=\soc\T M$.
\end{cor}
\begin{proof}
Since $B_j\in\scusp_j(M)$, Lemma~\ref{prefix} and \eqref{ranklength}
give
\[
 1\le\sum_{k>0}\len\D_k M\le\sum_{k>0}m_k(M)\le1 .
\]
Only $j$ contributes. By \eqref{imageformula},
$\soc\im\mathcal J_M=\Sigma_j(N)\ne0$. The image has rank at most
$d-2j$. Apply Lemma~\ref{singlelow}. If $M$ is simple,
$\len K=1$ and Corollary~\ref{soc} identifies $K$.
\end{proof}

\subsection{Source dimension two}
\prelim
\begin{prop}[Reducible lifts]\label{two}
If $d=2$ and $\Theta(\pi)$ is reducible, then $w=1$ and
$\Theta(\pi)$ is a nonsplit extension of length two.
\end{prop}
\begin{proof}
By \eqref{criterion}, $w=1$, hence $V_1=0$.
For $M=\pi^\vee$, \eqref{rankformula} gives $\D_1 M\ne0$.
By \eqref{indhom} and Corollary~\ref{bottomind},
\[
       \D_1 M\simeq N_{\rm z},\qquad M\into J_1(N_{\rm z})
\]
with $N_{\rm z}$ as in \eqref{zerochar}. On a covering Levi the
two inducing signs multiply to $+1$ on $\Delta\mu_2$.

The two Weyl terms of $U_1(J_1(N_{\rm z}))$ have real exponents
$-b,b$ with $b>0$ \cite[2.12]{BZ}, \cite[\S7.2]{FP}.
For split $\Ogp_2$ use its two torus cosets \cite{Ban}. Thus
\[
 1=\len\D_1 M\le c_1(M)\le c_1(J_1(N_{\rm z}))\le1 .
\]
Apply Corollary~\ref{oneextra}.
\end{proof}

\subsection{The three ranks in dimension four}\label{s:examples}
Take $G=\Sp_4$, $H=\Ogp_{2r}^{\mathrm{split}}$ and $r\ge4$. Then $b=r-2\ge2$,
$B_1=\{\nu^{-b}\}$ and $B_2=[-b-1,-b]$.
Write $(a,c')=\nu^a\bo\nu^{c'}$ and let $B$ be the standard Borel
of $\Sp_4$. Use the Klingen and Siegel parabolics $P_1$ and $P_2$,
respectively. Put
\[
 I_1(z)=\nu^z\rt\one\quad\text{on }\Sp_2,\qquad
 I(\sigma)=\sigma\rt\one\quad\text{on }\Sp_4 .
\]
We use $I_1(z)\in\Irr\Sp_2$ for real $|z|>1$
by \cite[p.~154, Theorem~7.1]{Tad}.

\prelim
\begin{lem}[Two Klingen terms]\label{weyl}
Let $\sigma\in\Irr\GL_2$ with $\Jac\sigma=(a,c')$. Then
\begin{equation}\label{kling}
 [R_{P_1} I(\sigma)]
    =[\nu^a\bo I_1(c')]+[\nu^{-c'}\bo I_1(a)]
\end{equation}
in the Grothendieck group. The weights of $R_B I(\sigma)$ are
\begin{equation}\label{words}
  (a,c'),\quad(a,-c'),\quad(-c',a),\quad(-c',-a).
\end{equation}
For a simple $M\into I(\sigma)$ with $a=-b$, one has
$\Hom_{G_1}(\D_1 M,I_1(c'))\ne0$.
\end{lem}
\begin{proof}
For $W_{P_1}\backslash W_{\Sp_4}/W_{P_2}$ the minimal representatives
are $1$ and $w$ with $(we_1,we_2)=(e_2,-e_1)$. Indeed
\[
 w(e_1-e_2)=e_1+e_2,\qquad w^{-1}(2e_2)=2e_1 .
\]
Both Levi intersections are tori. Apply \cite[2.12]{BZ} and then
transitivity. Finally,
\[
 M\into I(\sigma)\into\nu^a\rt I_1(c')
\]
by Borel reciprocity for $\sigma$. Use \eqref{indhom}.
\end{proof}

\prelim
\begin{lem}[The inducing data]\label{rows}
The following rows give $\Jac\sigma_i$ and the first coordinates
in \eqref{words}.
\[
\begin{array}{c|c|c}
 \sigma_i &(a,c')&\{a,-c'\}\\ \hline
 \sigma_1=\nu^{1/2-b}\St_2 &(1-b,-b)&1-b,\ b\\
 \sigma_2=\nu^{1/2-b}|_{\GL_2} &(-b,1-b)&-b,\ b-1\\
 \sigma_3=\nu^{-1/2-b}\St_2 &(-b,-b-1)&-b,\ b+1\\
 \sigma_4=\nu^{-1/2-b}|_{\GL_2} &(-b-1,-b)&-b-1,\ b
\end{array}
\]
For any simple constituent $M$ of $I(\sigma_i)$,
\begin{align}
 c_1(M)&\le\one_{\{a=-b\}}\len I_1(c')
              +\one_{\{-c'=-b\}}\len I_1(a),\label{c1upper}\\
 c_2(M)&=[R_B M:(-b-1,-b)]\le\one_{\{i=4\}} .\label{c2upper}
\end{align}
If $M\into I(\sigma_i)$, then $\nu^{-b}\in F_{\rm CZ}(M^\vee)$.
\end{lem}
\begin{proof}
Twist $\Jac\one=(-1/2,1/2)$ and $\Jac\St_2=(1/2,-1/2)$
by \cite[2.12]{BZ} and \cite[\S\S3.1--3.2]{Zel}.
Apply exactness to \eqref{kling} for \eqref{c1upper}. For
\eqref{c2upper}, use Lemma~\ref{borelmulti} on $R_{P_2}M$,
transitivity and \eqref{words}. The ordered weight $(-b-1,-b)$
occurs just once in row $4$ and nowhere else.

For a submodule apply MVW to the embedding in Lemma~\ref{weyl}.
Since $-b\in\{a,c'\}$, the factor assertion follows.
\end{proof}

For each row choose a simple $M_i\into I(\sigma_i)$ and set
$\pi_i=M_i^\vee$, $S_i=\theta(\pi_i)$.

\prelim
\begin{lem}[The two middle rows]\label{middlerows}
For $i=2,3$ put
\[
 N_2=\begin{cases}\one_{\Sp_2}&b=2,\\ I_1(1-b)&b>2,\end{cases}
 \qquad N_3=I_1(-b-1).
\]
Then $\D_1 M_i\simeq N_i$ and $c_1(M_i)=1$.
At $b=2$ one has $M_2=\one$.
\end{lem}
\begin{proof}
In row $3$ and in row $2$ for $b>2$, we have
$a=-b$, $-c'\ne-b$, $|c'|>1$. By Lemma~\ref{weyl}
and \eqref{c1upper},
\[
 \D_1 M_i\onto I_1(c')=N_i,\qquad
 1\le\len\D_1 M_i\le c_1(M_i)\le\len N_i=1 .
\]
For row $2$ at $b=2$,
\[
 R_{P_2}\one=\sigma_2,\qquad
 \one\into I(\sigma_2),\qquad [R_B I(\sigma_2):(-2,-1)]=1 .
\]
Each simple submodule contributes this weight, so $M_2=\one$.
Then $R_{P_1}M_2=\nu^{-2}\bo\one$.
\end{proof}

\prelim
\begin{prop}[The four lengths]\label{fourlengths}
For $r\ge4$, choose any simple submodules $M_i\into I(\sigma_i)$
as in \S\ref{s:examples}. Then
\[
\begin{array}{c|rrrr}
 i&1&2&3&4\\ \hline
 c_1(M_i)&0&1&1&0\\
 c_2(M_i)&0&0&0&1\\
 \rankZ\theta(\pi_i)&4&2&2&0\\
 \len\Theta(\pi_i)&1&2&2&2
\end{array}
\]
All three length-two lifts are nonsplit.
\end{prop}
\begin{proof}
Use \eqref{c1upper} and Lemma~\ref{middlerows} for $c_1$.
In \eqref{c2upper}, equality for $i=4$ follows from
$R_{P_2}M_4\onto\sigma_4=\xi_2$. Thus
\[
 \{k>0:\D_k M_i\ne0\}
 =\begin{cases}
 \varnothing&i=1,\\
 \{1\}&i=2,3,\\
 \{2\}&i=4
 \end{cases}
\]
by \eqref{ranklength} and Corollary~\ref{oneextra}.
Apply \eqref{rankformula}, \eqref{equiv} and \eqref{oneextension}.
\end{proof}

\prelim
\begin{ex}[Equal cuspidal supports]\label{ex:one}
The first two inducing words are Weyl conjugate. Nevertheless
\[
 \begin{array}{rcl}
 M\text{ a simple constituent of }I(\sigma_1)
     &\Longrightarrow&\len\T M=1,\\
 M\text{ a simple submodule of }I(\sigma_2)
     &\Longrightarrow&\len\T M=2 .
 \end{array}
\]
In particular the converse of the sufficient condition in
Lemma~\ref{orderedfactors} fails for every $r\ge4$.
\end{ex}
\begin{proof}
The words differ by a transposition. Apply \eqref{ranklength}
with $c_1=c_2=0$ in row $1$, and Proposition~\ref{fourlengths}
in row $2$. For $M_1\into I(\sigma_1)$, Lemma~\ref{rows} gives
$\nu^{-b}\in F_{\rm CZ}(\pi_1)$ despite $\len\Theta(\pi_1)=1$.
\end{proof}

\prelim
\begin{ex}[Different maximal indices and a proper image]\label{ex:two}
Set $N_3=I_1(-b-1)$. For $i=3,4$ one has
$B_2\in\scusp_2(M_i)$, yet the last nonzero indices differ.
\[
 \begin{array}{c|ccc}
     i&\D_1 M_i&\D_2 M_i&\max\{k:\D_k M_i\ne0\}\\ \hline
 3&N_3&0&1\\
 4&0&\one&2
 \end{array}
 \qquad S_4\simeq\hd\T_1 N_3\simeq\one_H .
\]
Although $(\mathcal J_{M_3})_T$ is onto by Lemma~\ref{opentest},
its cokernel on full lifts is $\one_H$. In fact,
\begin{equation}\label{fourmap}
 0\longrightarrow\soc\T M_3\longrightarrow\T M_3
 \xrightarrow{\ \mathcal J_{M_3}\ }\T_1 N_3
 \longrightarrow\one_H\longrightarrow0 .
\end{equation}
\end{ex}
\begin{proof}
For $i=3,4$ use $R_{P_2} M_i\onto\sigma_i$ and $\scusp(\sigma_i)=B_2$.
Lemma~\ref{middlerows}, Proposition~\ref{fourlengths} and
\eqref{oneextension} give the table and
\[
 \ker\mathcal J_{M_3}=\soc\T M_3,\qquad
 \im\mathcal J_{M_3}=\Sigma_1(N_3).
\]
The last inductions for $V$ and $V_1$ are $I(\sigma_4)=J_2(\one)$
and $N_3$, respectively, since $b'=b+1$ for $V_1$.
Corollary~\ref{bottomind} gives the common head $\T_2\one=\one_H$.
Its rank is $0<2$, so \eqref{equiv} and Proposition~\ref{two} give
$\T_1 N_3/\Sigma_1(N_3)\simeq\one_H$.
\end{proof}

\subsection{Unitarisable representations in the stable range}
Assume \eqref{range}. The exceptional pairs are
\begin{equation}\label{exception}
 (\Sp_{2j},\Ogp_{2j,2j})
   =(\Sp_d,\Ogp_{2d}^{\rm split}),\qquad d=2j>0 .
\end{equation}
We test all positive indices with the contracting element of
Lemma~\ref{contract}.

\prelim
\begin{lem}[A scalar on a Jacquet quotient]\label{average}
Let $M$ be simple unitarisable. Take $P_k=L_kU$ and $a=a_0^2$
as in Lemma~\ref{contract}. Suppose $0\ne q:M\to L$ is linear and
\[
 qM(u)=q\quad(u\in U),\qquad qM(a)=\lambda q .
\]
Then $|\lambda|\le1$. If $G=\Sp_d$ and $M\ne\one$,
then $|\lambda|<1$.
\end{lem}
\begin{proof}
Take $qv\ne0$ and $\zeta\in L^*$ with $\zeta(qv)=1$. By
Lemma~\ref{contract} and admissibility, some compact open $K$ gives
\[
 \lambda^l=(\zeta q)e_K M(a^l)v,\qquad
 |\lambda|^l\le\|(\zeta q)|_{M^K}\|\,\|v\| \quad(l\ge0).
\]
Hence $|\lambda|\le1$. For $G=\Sp_d$ and $M\ne\one$,
\[
 \widehat M^K=\overline{e_KM}=M^K,\qquad \widehat M^G=M^G=0 .
\]
For an orthonormal basis $(v_i)$ of the finite-dimensional $M^K$,
Howe--Moore \cite[Theorem~1.1]{Cio} gives
\[
 \|e_K M(a^l)v\|^2=\sum_i|\langle M(a^l)v,v_i\rangle|^2
   \longrightarrow0
\]
since $a^l$ escapes compact sets. Thus $\lambda^l\to0$.
\end{proof}

\prelim
\begin{lem}[A test for positive indices]\label{unitbound}
Let $r\ge d$ and let $M$ be simple unitarisable. For $1\le k\le w$,
\[
 \D_k M\ne0
 \quad\Longleftrightarrow\quad
 \eqref{exception}\text{ holds},\quad M=\one,\quad k=1 .
\]
\end{lem}
\begin{proof}
Suppose $\D_k M\ne0$. On the quotient $q:M\onto\D_k M$,
\eqref{moduli} and \eqref{der} give $qM(a)=\lambda q$. Since $c_W$
is unitary,
\begin{equation}\label{bound}
 |\lambda|^2=\nu(a)^{s_k},\qquad
 s_k=d-k-\eps-2\alpha_k=2d-m-2k-2\eps .
\end{equation}
Now $0<\nu(a)=|t|_E^{2k}<1$. By Lemma~\ref{average},
\[
 0\le s_k=-(m-2r)-2(r-d)-2(k-1)-2(1+\eps)\le0 .
\]
Thus $m=2r=2d$, $k=1$ and $\eps=-1$. Hence $W$ is split,
$G=\Sp_d$ is linear and $|\lambda|=1$. The strict inequality
in Lemma~\ref{average} forces $M=\one$.
Conversely, in \eqref{exception} one has $c_W=1$ and
\begin{equation}\label{endpointjac}
 b=d/2,\qquad R_{P_1}\one=\nu^{-b}\bo\one,\qquad\D_1\one=\one .
\end{equation}
\end{proof}

\prelim
\begin{lem}[The residual lift]\label{endpointinput}
In \eqref{exception}, $c_k(\one)=\one_{\{k=1\}}$ for $1\le k\le w$
and $\T_1\one$ is simple.
\end{lem}
\begin{proof}
By \eqref{moduli},
\[
 U_k(\one)=\nu^{-(d-k+1)/2}|_{\GL_k}\bo\one,\qquad
 \xi_k=\nu^{-(d+k-1)/2}|_{\GL_k}.
\]
The characters agree exactly for $k=1$. For $d=2$ we have
$V_1=0$ and $\T_1\one=\one_H$. For $d>2$, Lemma~\ref{unitbound}
applied to $(V_1,W)$ gives
\[
 r=d>\dim V_1\quad\Longrightarrow\quad
 \D_j^{V_1}\one=0\quad(1\le j\le w-1).
\]
Use \eqref{rankformula} and \eqref{equiv} for $V_1$.
\end{proof}

\prelim
\begin{prop}[Unitarisable inputs]\label{unitary}
For irreducible unitarisable $\pi$ in \eqref{range},
\[
 \Theta(\pi)\ne\theta(\pi)
 \quad\Longleftrightarrow\quad
 \eqref{exception}\text{ holds and }\pi=\one .
\]
In this case there is a nonsplit exact sequence
\begin{equation}\label{length}
 0\longrightarrow\soc\Theta(\one)\longrightarrow\Theta(\one)
 \xrightarrow{\ \mathcal J_{\one}\ }\T_1\one\longrightarrow0
\end{equation}
with simple end terms of ranks $d$ and $d-2$, respectively.
\end{prop}
\begin{proof}
Put $M=\pi^\vee\simeq\overline{\pi}$, using the invariant
Hermitian form and admissibility. By \eqref{equiv} and \eqref{rankformula},
\[
 \Theta(\pi)\ne\theta(\pi)
 \quad\Longleftrightarrow\quad
 \D_k M\ne0\ \text{for some }1\le k\le w .
\]
Lemma~\ref{unitbound} gives the equivalence, since $w=d/2\ge1$
in \eqref{exception}. In that case \eqref{endpointjac} and
Lemma~\ref{endpointinput} give
\[
 \D_1\one=\one,\qquad \sum_{k=1}^w c_k(\one)=c_1(\one)=1,\qquad
 \Sigma_1(\one)=\T_1\one .
\]
Apply Corollary~\ref{oneextra} to obtain \eqref{length} and
Corollary~\ref{soc} for $V$ and $V_1$ to obtain the ranks.
\end{proof}

\subsection{An explicit generator of the socle}
Assume \eqref{exception}. Then $Y^\flat=Y$, $\Wzero=0$.
Write $X=X_1$ and $P=P_1$.

\prelim
Put $\mathscr U=\Isom_F(Y,V)$, the open set of invertible linear maps.
Extend $\Phi\in\Sch(\mathscr U)$ by zero and write
\[
   O_x(\Phi)=\int_G\Phi(gx)\dd g,\qquad x\in\mathscr U .
\]
The map $g\mapsto gx$ identifies $G$ with the closed fibre $C_{x^*x}$.
Thus the integrand has compact support.

\prelim
\begin{lem}[Full-rank tests]\label{twotests}
For $\Phi\in\Sch(\mathscr U)$ one has
\begin{equation}\label{orbital}
 [\Phi]\in\soc\Theta(\one),\qquad
 \langle H[\Phi]\rangle=\soc\Theta(\one)
 \iff O_x(\Phi)\ne0\quad\text{for some }x\in\mathscr U .
\end{equation}
In particular every nonempty compact open $K\subseteq\mathscr U$
gives a generator $[\one_K]$.
\end{lem}
\begin{proof}
For $u:Y\to V_1$ and $B:Y\to X$,
\[
 \im g^{-1}(u+B)\subseteq g^{-1}X^\perp\subsetneq V
 \quad\Longrightarrow\quad \Phi(g^{-1}(u+B))=0 .
\]
Hence $\mathcal J_{\one}[\Phi]=0$ by \eqref{fourier} and \eqref{integral}.
Its kernel is simple by \eqref{length}.

By \eqref{gram} and \eqref{inttop} the image of $[\Phi]$ at $T$ is
\[
 [\Phi]_T=
 \begin{cases}
 O_x(\Phi)& T=x^*x,\quad x\in\mathscr U,\\
 0&\text{otherwise},
 \end{cases}
\]
using the trivial coefficient and compatible Haar measures.
Lemma~\ref{fibres} detects zero vectors, giving \eqref{orbital}.
For $x\in K$, the set $\{g:gx\in K\}$ is compact open and contains $1$.
\end{proof}

\prelim
\begin{ex}[A test with zero integral]\label{boundary}
For $\Sp_2\times\Ogp_4^{\mathrm{split}}$, identify $Y,V$ with $F^2$.
Let $K\subseteq\GL_2(F)$ be compact open, $1\in K$, with
$\det K\cap(-\det K)=\varnothing$. Put
\[
  a=\operatorname{diag}(-1,1),\qquad \Phi=\one_K-\one_{aK}.
\]
Then $\int_{\Hom_F(Y,V)}\Phi(x)\dd x=0$ and
\[
 0\longrightarrow\langle H[\Phi]\rangle\longrightarrow\Theta(\one)
    \xrightarrow{\ \mathcal J_{\one}\ }\one_H\longrightarrow0 .
\]
\end{ex}
\begin{proof}
Such $K$ exist by continuity of $\det$ and $1\ne-1$ in $F$.
Left multiplication by $a$ preserves additive volume.
Since $G=\SL_2(F)$,
\[
  G\cap aK=\varnothing,\qquad O_1(\Phi)=\vol_G(G\cap K)>0 .
\]
Use Lemma~\ref{twotests} and \eqref{length} with $V_1=0$.
\end{proof}

\subsection{The parameter \texorpdfstring{$\ell_{\rm CZ}=-3$}{ell = -3}}\label{s:cz}
In the notation of \cite[p.~718]{CZ} one has
\begin{equation}\label{gapcz}
 n_{\rm CZ}=d,\qquad \epsilon_0=-\eps,\qquad
 \ell_{\rm CZ}=d-m-\eps,\qquad b=(1-\ell_{\rm CZ})/2 .
\end{equation}

\prelim
\begin{rem}[The endpoint in Chen and Zou]\label{comparison}
Assume \eqref{range}. For $\ell_{\rm CZ}=-3$ and $w>1$,
\[
 4\le2w\le d,\qquad 2d\le2r\le m=d+3-\eps\le d+4 .
\]
Thus $d=r=4$, $m=8$ and $\eps=-1$. The resulting pair
$(\Sp_4,\Ogp_8^{\rm split})$ belongs to \eqref{exception}
and lies outside the list in \cite[p.~728]{CZ}.

In \cite[pp.~728--729]{CZ}, Theorem~7.1 assumes membership in
$\R^\dagger$ and Corollary~7.3 excludes all of \eqref{exception}.
For $\pi=\one$ in \eqref{exception}, \eqref{endpointjac} gives
\[
 \one\into\nu^{-b}\rt\one,\qquad \nu^{-b}\in F_{\rm CZ}(\one),
 \qquad\one\notin\R^\dagger
\]
by \cite[pp.~722--723, Definitions~4.1(3) and 4.2]{CZ}.
\end{rem}

\section{Top homology on orthogonal subgroups}\label{s:branch}
We now drop \eqref{range}. In this section let
\[
 V=C\perp D,\quad G=\SO(V),\quad J=\SO(C),\quad
 (w,h)=(\wi(V),\wi(C)),\quad h\ge2 .
\]
Put $a_C=\dim C-2h$. Here $V$ plays the role of $A$ in Theorem~\ref{branch}.
For smooth $G$-modules $M$ and $J$-modules $L$ write
$B_i(M,L)=H_i(J,M|_J\otimes L)$.

Here and below, split $C$ means $C\simeq\Hyp^h$. The only
homological inputs from the preceding sections are \eqref{dualall},
\eqref{shapiro}, \eqref{diag} and Lemma~\ref{koszul}.

\subsection{Top cycles and dilations}
\prelim
\begin{lem}[Top cycles]\label{cycles}
For every smooth $J$-module $U$,
\begin{equation}\label{cyclesin}
 H_h(J,U)\simeq\Hom_J(\St_J,U).
\end{equation}
\end{lem}
\begin{proof}
Put $U^+=U^{Z(J)}$. The centre is finite and acts trivially on
$\St_J$. We use the smooth form of Schneider--Stuhler duality
\cite{NP,SS}. Averaging and \cite[Theorem~1]{NP} at $i=0$ give
\[
 H_h(J,U)=H_h(J,U^+)
 \simeq\Hom_J(\St_J,U^+)=\Hom_J(\St_J,U),
\]
since $d_s(\St_J)=h$ and the Aubert dual of $\St_J^\vee$ is $\one$
\cite{Aub,NP}.
The cited theorem allows arbitrary smooth $U^+$ in this central block.
\end{proof}

\prelim
\begin{lem}[Passing to a simple subquotient]\label{support}
If $S\into M|_J$ is simple, some simple subquotient $\pi$ of $M$
satisfies $S\into\pi|_J$. In particular
\[
 B_h(M,\one)\ne0\quad\Longrightarrow\quad
 B_h(\pi,\one)\ne0,\quad\dim\pi=\infty
\]
for some such $\pi$.
\end{lem}
\begin{proof}
Take $0\ne v\in S$. For a maximal proper submodule
$R\subsetneq\langle Gv\rangle$,
\[
 v\notin R\quad\Longrightarrow\quad S\cap R=0
 \quad\Longrightarrow\quad
 S\into\pi|_J,\qquad \pi=\langle Gv\rangle/R .
\]
Such $R$ exists by cyclicity. Apply \eqref{cyclesin} with
$S=\St_J$, which is infinite-dimensional.
\end{proof}

\subsection{The stabiliser of a line}
Write $V=Fe\oplus X\oplus Ff$ with $e,f$ isotropic, $(e,f)=1$,
$\dim X>0$ and $Q(z)=(z,z)/2$. Let $N$ be the unipotent radical
of $\st_G(Fe)$ and $a(t)=\operatorname{diag}(t,1,t^{-1})$.
Write $\bar N$ for the opposite radical. For $y\in X$ use
\[
 n(y)e=e,\qquad n(y)x=x-(y,x)e,\qquad n(y)f=f+y-Q(y)e ,
\]
and let $\bar n(y)$ interchange the roles of $e,f$ in this formula.

\prelim
\begin{lem}[Exchanging the two radicals]\label{exchange}
Put $E_0=\langle N,\bar N\rangle$. For $q=Q(y)\ne0$ let
$s_yx=x-(y,x)y/q$ and $w_y=n(y)\bar n(y/q)n(y)$. Then
\begin{equation}\label{weylrule}
 \begin{gathered}
 w_y(\alpha e+x+\beta f)=-q\beta e+s_yx-q^{-1}\alpha f,\\
 w_y^2=1,\qquad
 w_y n(z)w_y^{-1}=\bar n(-q^{-1}s_yz).
 \end{gathered}
\end{equation}
In particular $w_yNw_y^{-1}=\bar N$.
\end{lem}
\begin{proof}
In $(e,X,f)$-coordinates the three factors, read from the right, give
\[
 \begin{aligned}
 & (A,x+\beta y,\beta),\qquad A=\alpha-(y,x)-q\beta,\\
 & (A,s_yx+\alpha y/q,-\alpha/q),\\
 & (-q\beta,s_yx,-\alpha/q).
 \end{aligned}
\]
Use $s_y^2=1$ and $Q(s_yz)=Q(z)$ to obtain
$w_y n(z)=\bar n(-s_yz/q)w_y$.
\end{proof}

\prelim
\begin{lem}[The subgroup generated by the two radicals]\label{opprad}
The group $E_0$ is normal of finite index in $G$.
\end{lem}
\begin{proof}
For $v=\alpha e+x+\beta f\ne0$ with $Q(v)=0$,
\[
 \begin{array}{ll}
 \beta\ne0 & \beta^{-1}v=n(x/\beta)f,\\
 \beta=0 & (\bar n(\pm z)v,e)=-\alpha Q(z)\mp(z,x).
 \end{array}
\]
In the second row both signs cannot vanish for every $z$, by
nondegeneracy. Since $w_yFe=Ff$, we get $G=E_0\st_G(Fe)$.
For $m=\operatorname{diag}(t,g,t^{-1})$ in the Levi,
\[
 mn(z)m^{-1}=n(tgz),\qquad m\bar n(z)m^{-1}=\bar n(t^{-1}gz).
\]
Thus $E_0$ is normal. Extend $s_y$ by the identity on $Fe+Ff$.
By \eqref{weylrule}, for $Q(y)Q(z)t\ne0$,
\[
 w_yw_z=a(Q(y)/Q(z))s_ys_z,\qquad w_{ty}w_y=a(t^2).
\]
Modulo $E_0$, $s_ys_z$ is represented by $a(Q(z)/Q(y))$.
Cartan--Dieudonn\'e \cite[Theorem~1.5.4]{Scharlau} gives $\SO(X)=\langle s_ys_z\rangle$.
Hence $F^\times/F^{\times2}\onto G/E_0$ via $t\mapsto a(t)E_0$.
The source is finite.
\end{proof}

\prelim
\begin{lem}[Isotropic lines]\label{dilation}
For a uniformiser $\varpi$,
\[
  v\in M^N\quad\text{or}\quad a(\varpi)v\in \C^\times v
        \quad\Longrightarrow\quad \dim_{\C}\langle Gv\rangle<\infty .
\]
\end{lem}
\begin{proof}
Put $a=a(\varpi)$. If $av=\lambda v$, $\lambda\ne0$, use
\[
 a^j n(z)a^{-j}=n(\varpi^jz),\qquad
 a^{-j}\bar n(z)a^j=\bar n(\varpi^jz).
\]
For $j\gg0$ the right sides fix $v$, so both radicals fix $v$.

If only $v\in M^N$ is given, take $Q(y)\ne0$. For $|t|$ large,
$ty/Q(ty)=y/(tQ(y))$ is small, hence $\bar n(ty/Q(ty))v=v$.
Thus $w_{ty}v=v$ and Lemma~\ref{exchange} gives $v\in M^{\bar N}$.
In either case $\dim\langle Gv\rangle\le[G:E_0]$ by Lemma~\ref{opprad}.
\end{proof}

\subsection{Projection onto the line radical}
Choose a hyperbolic pair $e,f$ in $D$. Let
$D=Fe\oplus U\oplus Ff$, $X=C\perp U$. Identify $\wh N$ with $X$
by the bilinear form and $\psi$. Put $M_z=M_{N,\psi_z}$,
$M_0=M_N$. By Lemma~\ref{fibres} and \cite[\S\S5.10--5.14]{BZ},
\[
 \supp(m)=\{z:m_z\ne0\},\qquad
 \supp\Big(\sum_j m_j\otimes l_j\Big)=\bigcup_j\supp(m_j)
\]
for independent $l_j$, with $N$ acting on $M$ alone.
Each support is compact since its complement is open and a compactly
supported multiplier fixes the vector. Support in $\{0\}$ gives
$N$-invariance.

\prelim
\begin{lem}[Restriction to a closed orbit]\label{closedorbit}
Let $A\in\Hom_J(\St_J,M|_J\otimes L)$ have a nonzero germ at $z$.
If $Jz$ is closed in an invariant open set containing the supports
of all values of $A$, and $J_z$ is unimodular, then
\begin{equation}\label{reduction}
 H_h(J_z,M_z\otimes L|_{J_z})\ne0 .
\end{equation}
\end{lem}
\begin{proof}
Restriction to the orbit, with \cite[\S\S5.10--5.14]{BZ}, gives
\[
 \St_J\longrightarrow\cind_{J_z}^J(M_z\otimes L|_{J_z})
\]
with nonzero image. Apply \eqref{cyclesin} and \eqref{shapiro}.
\end{proof}

\parhead{Orbits of vectors}
For nondegenerate $B$ with $\dim B\ge3$, Witt extension
\cite[Theorem~1.5.3]{Scharlau} gives
\begin{equation}\label{normorbit}
 \SO(B)z=\{z'\in B\smallsetminus\{0\}:Q(z')=Q(z)\}\qquad(z\ne0).
\end{equation}
For isotropic vectors, first extend both to hyperbolic pairs.
Put $P=(z')^\perp$. Since $\dim(P/\rad P)\ge1$, a reflection in a
nonsingular vector of $P$ corrects the determinant if needed.

\prelim
\begin{lem}[A nonsingular component]\label{orbit}
Suppose a value of $A\in\Hom_J(\St_J,M|_J\otimes L)$ has a nonzero germ
at $z=x+u$, $x\in C$, $u\in U$,
$Q(x)\ne0$. Put $C_x=C\cap x^\perp$. Then
\[
 H_h(\SO(C_x),M_z\otimes L|_{\SO(C_x)})\ne0,\qquad \wi(C_x)=h .
\]
\end{lem}
\begin{proof}
By \eqref{normorbit} for $C$,
\[
 Jz=\{x'+u:Q(x')=Q(x),\ x'\in C\},\qquad J_z=\SO(C_x).
\]
The orbit is closed and $J_z$ is unimodular. Lemma~\ref{closedorbit}
gives nonvanishing. The building bound and $C_x\subseteq C$ give
$h\le\wi(C_x)\le\wi(C)=h$.
\end{proof}

\prelim
\begin{lem}[Two reflections]\label{reflection}
Let $z=x+u\in C\perp U$ with $Q(x)=0$. Take $y\in C$, $v\in U$
with $a=Q(y)\ne0$, $b=Q(v)\ne0$. Put $c=(x,y)$, $d'=(u,v)$,
$D_t=a+t^2b$ and $g_t=s_{y+tv}s_y$ for $D_t\ne0$. Then
\begin{equation}\label{quad}
 D_t^2 Q(\pr_C g_t z)=t(ad'+tbc)(td'-c).
\end{equation}
If the left side vanishes at three distinct nonzero $t$ with
$D_t\ne0$, then $c=d'=0$.
\end{lem}
\begin{proof}
Using $s_yz=z-(z,y)y/Q(y)$ gives $\pr_C g_t z=x+\lambda_t y$ with
\[
 \lambda_t=-\frac ca+\frac{c-td'}{D_t},\quad
 aD_t\lambda_t=-t(ad'+tbc),\quad D_t(c+a\lambda_t)=a(c-td').
\]
Now $Q(x+\lambda_t y)=\lambda_t(c+a\lambda_t)$.
Among three such parameters two annihilate the same affine factor.
That factor vanishes identically. Since $ab\ne0$, either choice
gives $c=d'=0$.
\end{proof}

\prelim
\begin{lem}[Rotating the support]\label{rotate}
Let $A\in\Hom_J(\St_J,M|_J\otimes L)$ and suppose $\dim U>0$.
If every value of $A$ is supported on
\[
                     \{x+u\in X:Q(x)=0\},
\]
then all its coefficients in $M$ are fixed by $N$.
\end{lem}
\begin{proof}
Let $m$ be a coefficient, $K\subseteq\SO(X)$ an open subgroup
fixing $m$ and $z=x+u\in\supp m$. Then
\[
 Kz\subseteq\supp m,\qquad Q(\pr_C gz)=0\quad(g\in K).
\]
For nonsingular $y\in C$, $v\in U$ we have $g_t\to1$ as $t\to0$.
Take three distinct nonzero $t$ small enough that $D_t\ne0$
and $g_t\in K$. Lemma~\ref{reflection} gives $(x,y)=(u,v)=0$.

Nonsingular vectors span each space. Indeed, for isotropic $y_0$
and nonsingular $y_1$,
$Q(y_0+y_1)+Q(y_0-y_1)=2Q(y_1)\ne0$.
Thus $x=u=0$. Support at zero gives $m\in M^N$.
\end{proof}

\subsection{Split subgroup}
\prelim
\begin{lem}[Hyperbolic complement]\label{plane}
If $C$ is split and $D=\Hyp$, then
\begin{equation}\label{inj}
          B_h(M,L)\into H_h(J,M_N\otimes L).
\end{equation}
\end{lem}
\begin{proof}
Here $X=C$. If $0\ne A:\St_J\to\ker(M\to M_N)\otimes L$, then
\[
 \supp A(v)\subseteq\{x\in C:Q(x)=0,\ x\ne0\}
\]
by Lemma~\ref{orbit}, since $Q(x)\ne0$ gives $\wi(C_x)<h$.
This is one orbit, closed in $C\smallsetminus\{0\}$ by
\eqref{normorbit}. Lemma~\ref{closedorbit} would give
\[
 H_h(J_x,M_x\otimes L|_{J_x})\ne0,\qquad
 J_x=N_x\rtimes\SO(\Hyp^{h-1})
\]
for a nonzero isotropic vector $x$. The vector stabiliser $J_x$ is
unimodular. Exact $N_x$-coinvariants and the building bound $h-1$
give a contradiction. Use left exactness in \eqref{cyclesin}.
\end{proof}

\prelim
\begin{lem}[Lifting a dilation eigenvector]\label{eigen}
If $C$ is split, $D=\Hyp$, $M$ admissible and $B_h(M,L)\ne0$,
then $M$ has a nonzero finite-dimensional submodule.
\end{lem}
\begin{proof}
Put $a=a(\varpi)$. By \cite[Theorem~3.3.1]{Cass}, $M_N$ is
admissible. Since $a$ is central in the Levi, it acts locally
finitely on $M_N$. For a generator $v$ of $\St_J$ we have
$a$-equivariant injections
\[
 B_h(M,L)\into\Hom_J(\St_J,M_N\otimes L)
       \xrightarrow{\ \mathrm{ev}_v\ } M_N\otimes L
\]
by \eqref{inj} and \eqref{cyclesin}. Thus $B_h(M,L)$ has an
$a$-eigenvector. Evaluate it in $M\otimes L$ via \eqref{cyclesin}
and take a nonzero coefficient in $M$. Apply Lemma~\ref{dilation}.
\end{proof}

\prelim
\begin{lem}[Consequences for restrictions]\label{noborel}
For split $C$, if $B_h(M,L)=0$ for every $L$, then
$\Ext^h_J(M|_J,X)=0$ for admissible $X$, and
$S\into M|_J$, $S$ simple, implies $R_B S=0$ for a Borel $B$.
\end{lem}
\begin{proof}
For admissible $X$ use \eqref{dualall} with $X^{\vee\vee}=X$ to obtain
\[
 \Ext_J^h(M|_J,X)\simeq H_h(J,M|_J\otimes X^\vee)^*=0 .
\]
If $S\into M|_J$ is simple with $R_B S\ne0$ for a Borel $B=TN$,
choose a character $\xi\into R_B S$ by finite length. Lemma~\ref{koszul}
and \eqref{diag} give
\[
 0\ne H_h(T,\xi^{-1}\otimes R_B S)
   \simeq H_h(J,S\otimes i_B\xi^{-1})\into B_h(M,i_B\xi^{-1})=0 ,
\]
a contradiction. Indeed, tensoring the inclusion with $i_B\xi^{-1}$
preserves injectivity, and \eqref{cyclesin} identifies top homology
with the left exact functor $\Hom_J(\St_J,-)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{branch}\,\ref{split}]
Suppose $B_h(M,L)\ne0$. For $Q(x)\ne0$ we have $\wi(C_x)<h$.
By Lemma~\ref{orbit} every value of a top cycle is supported on
$Q(x)=0$. For $U\ne0$ Lemmas~\ref{rotate} and \ref{dilation}
give a nonzero finite-dimensional submodule.

For $U=0$, admissibility and Lemma~\ref{eigen} give the same
contradiction. Apply Lemma~\ref{noborel}.
\end{proof}

\begin{cor}\label{noembed}
For split $C$ and isotropic $D$, an infinite-dimensional simple $J$-module $S$ with $R_B S\ne0$ cannot embed in the restriction of \emph{any} smooth $G$-module.
\end{cor}
\begin{proof}
Lemma~\ref{support} gives a simple $\pi$ with $S\into\pi|_J$.
Then $\pi$ is infinite-dimensional and admissible.
Apply Theorem~\ref{branch}\,\ref{split}.
\end{proof}

\subsection{Descent in the anisotropic dimension}

\prelim
\begin{lem}[The smaller ambient space]\label{ambient}
Let $X=C\perp U$, $z=x+u$ with $x\in C$, $u\in U$ and $Q(x)\ne0$.
There is a nondegenerate $V'\subseteq X$ with
\[
 C_x\subseteq V'\subseteq z^\perp,\qquad
 \wi(V')\ge\wi(X)-1 .
\]
\end{lem}
\begin{proof}
For $Q(z)\ne0$ take $V'=X\cap z^\perp$ and intersect a maximal
isotropic subspace with $z^\perp$. For $Q(z)=0$,
$Q(u)=-Q(x)\ne0$. The plane $Fx+Fu$ has hyperbolic basis
\[
 e'=x+u,\qquad f'=(x-u)/(4Q(x)),\qquad
 Q(e')=Q(f')=0,\quad(e',f')=1 .
\]
Take $V'=X\cap(Fx+Fu)^\perp$.
\end{proof}

\prelim
\begin{lem}[One descent step]\label{descentstep}
Assume $a_C>0$, $w-h>2a_C$ and $B_h(M,\one)\ne0$.
There exist quadratic spaces $C'\subseteq V'$ and a smooth
$\SO(V')$-module $M'$ such that
\[
\begin{gathered}
 \wi(C')=h,\qquad a_{C'}=a_C-1,\qquad \wi(V')\ge w-2,\\
 H_h(\SO(C'),M'|_{\SO(C')})\ne0 .
\end{gathered}
\]
\end{lem}
\begin{proof}
By Lemma~\ref{support} take $M$ simple infinite-dimensional.
Intersecting a maximal isotropic subspace of $C_{\an}\perp D$
with $D$ gives
\[
 \wi(D)\ge w-h-a_C>a_C\ge1 .
\]
Thus $D=Fe\oplus U\oplus Ff$ with $U\ne0$.
By \eqref{cyclesin} and Lemmas~\ref{rotate} and \ref{dilation},
some value of a nonzero top cycle has a nonzero germ at $z=x+u$
with $Q(x)\ne0$. Take $C'=C_x$ in Lemma~\ref{orbit} and $V'$ in
Lemma~\ref{ambient}. Then
\[
 \SO(C')\subseteq\SO(V')\subseteq\SO(X)_z,\qquad
 \wi(V')\ge\wi(X)-1=w-2 .
\]
Set $M'=M_z|_{\SO(V')}$. Lemma~\ref{orbit} gives nonvanishing
and $\wi(C')=h$. Since $\dim C'=\dim C-1$, $a_{C'}=a_C-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{branch}\,\ref{general}]
Induct on $a_C$. If $a_C=0$, $w>h$ implies that $D$ is isotropic.
Apply Lemma~\ref{support} and part~\ref{split}.
Otherwise Lemma~\ref{descentstep} would give
\[
 \wi(V')-h\ge w-2-h>2(a_C-1)=2a_{C'},
\]
contrary to induction. For full groups use
$H_h(\Ogp(C),M)=H_h(J,M)_{\Ogp(C)/J}$ by finite-index averaging.
\end{proof}

\parhead{The Steinberg obstruction}
By \eqref{cyclesin} and \eqref{trivial},
\[
 w-h>2a_C\ \Longrightarrow\ \Hom_J(\St_J,M|_J)=0
 \quad\text{for every smooth }M .
\]
The hypothesis on finite-dimensional submodules in part~\ref{split}
is essential even for split $C$ and isotropic $D$.
Indeed $B_h(\one,\St_J)=\End_J(\St_J)\simeq\C$.

\section{A stronger bound for orthogonal sources}\label{s:refine}
Take $G=\Ogp(V)$, $H=\Sp_{2r}$ or its cover, and set $s=d-r$.

\prelim
\begin{lem}[Eliminating the Witt index]\label{integerbound}
For $s,w,i,n\in\Z$, the system
\begin{equation}\label{witness}
 i\le h\le w-n,\qquad 2h\le s-n,\qquad
 h=i\ \Longrightarrow\ w-n-i\le2(s-n-2i)
\end{equation}
has an integral solution $h$ if and only if
\[
 n\le\min\{w-i,\ s-2i-\min(2,(w+i-s)_+)\}.
\]
\end{lem}
\begin{proof}
Put $A=w-i-n$, $B=s-2i-n$ and $t=h-i$. Then \eqref{witness} reads
\[
 0\le t\le A,\qquad 2t\le B,\qquad t=0\ \Longrightarrow\ A\le2B .
\]
Necessarily $A,B\ge0$. In this range $t=0$ works for $A\le2B$.
For $A>2B$ we have $A\ge1$, so a solution exists exactly when
$B\ge2$, with $t=1$. Equivalently,
\[
 A\ge0,\qquad B\ge\min\{2,(A-B)_+\}.
\]
Substitute $A-B=w+i-s$.
\end{proof}

\prelim
\begin{thm}[Rank bound for orthogonal sources]\label{refined}
If $i\ge2$ and $\Lft_i M\ne0$, then
\begin{equation}\label{newrank}
 \rankZ\Lft_i M\ge
 \max\{r-w+i,\ 2r-d+2i+\min(2,(w+i-s)_+)\}.
\end{equation}
\end{thm}
\begin{proof}
Take a maximal form $T$ with $(\Lft_i M)_T\ne0$.
Let $e=\rk T$ and $n=r-e$. Proposition~\ref{stabiliser} gives
\[
 V_n=C\perp V_T,\qquad
 c:=\dim C=s-n,\qquad i\le h:=\wi(C)\le w-n .
\]
Put $A_n=R_{P_n}M|_{\SO(V_n)}$. Since $\Wzero=0$, the residual
oscillator is trivial on $\SO(C)$. Finite-index averaging in
\eqref{geom} gives
\[
 H_i(\SO(C),A_n|_{\SO(C)})\ne0 .
\]
If $i=h$, Theorem~\ref{branch}\,\ref{general} yields
$w-n-h\le2(c-2h)$. This is \eqref{witness}. Apply
Lemma~\ref{integerbound} and substitute $n=r-e$.
\end{proof}

\prelim
If $w=0$ or $s\le1$, then $p(V,W)=0$ by \eqref{pdineq}.
For Lemma~\ref{feasible} and Corollary~\ref{improve} write
\[
 w\ge1,\qquad s=2u+\delta,\qquad u\ge1,\quad \delta\in\{0,1\}.
\]
Put
\begin{equation}\label{caps}
 L_*=\max\{1,\min(w,s-w)\},\qquad
 U_*=\min\{w,u-\one_{\{u\ge2,\ w-u>2\delta\}}\}.
\end{equation}

\prelim
\begin{lem}[Feasible degrees]\label{feasible}
For $i\ge2$ there exist integers $0\le n\le r$ and $h$ satisfying
\eqref{witness} if and only if $i\le U_*$. For $i=u\ge2$, all solutions
with $0\le n\le r$ are given by
\begin{equation}\label{toprow}
 h=u,\qquad 0\le n\le\min\{r,w-u,\delta,2\delta-(w-u)\}.
\end{equation}
\end{lem}
\begin{proof}
By Lemma~\ref{integerbound} the admissible $n$ form the interval
\[
 0\le n\le N_i:=\min\{r,w-i,s-2i-\min(2,(w+i-s)_+)\}.
\]
For $i\ne u$ use
\[
 i>u\Rightarrow N_i<0,\qquad
 i<u\Rightarrow s-2i\ge2\Rightarrow
           (N_i\ge0\iff i\le w).
\]

For $i=u$, write $j=w-u$. Then \eqref{witness} reduces to
\[
 2u\le2h\le2u+\delta-n,\qquad
 h=u,\qquad n\le j,\qquad j-n\le2(\delta-n).
\]
This is \eqref{toprow}. It admits $n=0$ exactly for
$0\le j\le2\delta$, giving $U_*$.
\end{proof}

\prelim
\begin{cor}[When the bounds coincide]\label{improve}
One has
\begin{equation}\label{new}
              L_*\le p(V,W)\le U_* .
\end{equation}
Moreover
\begin{equation}\label{unique}
 L_*=U_*\iff
 w\le u+1\quad\text{or}\quad u=1\quad\text{or}\quad
 (u=2\ \text{and}\ w-u>2\delta).
\end{equation}
In these cases
\begin{equation}\label{families}
 p(V,W)=
 \begin{cases}
 w & w\le u,\\
 u-1+\delta & w=u+1,\ u\ge2,\\
 1 & \text{in the remaining cases of \eqref{unique}}.
 \end{cases}
\end{equation}
\end{cor}
\begin{proof}
Since $w+a-r=s-w$, \eqref{pdineq} gives $L_*\le p\le\min(w,u)$.
If $p=1$, then $p\le U_*$. For $p\ge2$ choose $M\in\Irr G$
with $\Lft_p M\ne0$ by \eqref{simpleext}. Theorem~\ref{refined} and
Lemma~\ref{integerbound} give \eqref{witness} for $n=r-\rankZ\Lft_p M$.
Apply Lemma~\ref{feasible}.

For $w\le u$ both bounds equal $w$. For $u=1$ both equal $1$.
Otherwise $j=w-u>0$, $u\ge2$ and
\begin{equation}\label{width}
 U_*-L_*=\min\{u-1,j-\delta\}-\one_{\{j>2\delta\}} .
\end{equation}
For $j=1$, $L_*=U_*=u-1+\delta$. For $j\ge2$,
\[
 \begin{array}{c|c|c}
 & U_*-L_* & \text{condition for equality}\\ \hline
 j\le2\delta &\min\{u-1,j-\delta\}\ge1 & \text{none}\\
 j>2\delta &\min\{u-2,j-\delta-1\} & u=2
 \end{array}
\]
since $j-\delta\ge2$ in the second row.
\end{proof}

\prelim
\begin{ex}[All indices for one eight-dimensional source]\label{table}
For $V=\Hyp^3\perp A$ with $A$ an anisotropic quadratic plane,
\[
\begin{array}{c|ccccccccc}
 r &0&1&2&3&4&5&6&7&\ge8\\ \hline
 \text{upper bound in \eqref{pdineq}}&3&3&3&2&2&1&1&0&0\\
 p(V,W)&3&3&3&2&1&1&1&0&0\\
 \T\text{ faithful}&-&-&-&-&-&-&-&-&+
\end{array}
\]
\end{ex}
\begin{proof}
Substitute $(d,w,a)=(8,3,2)$ in \eqref{pdineq} and \eqref{thrfaith}.
Only $r=4$ leaves two possibilities. Here $(u,\delta,w)=(2,0,3)$,
so \eqref{families} gives $p=1$.
\end{proof}

\parhead{The split family}
For $V=\Hyp^{u+1}$, $r=2$ and $u\ge2$, \eqref{families} gives $p=u-1$.
The excluded degree $u$ illustrates Lemma~\ref{plane}. Indeed, \eqref{geom}
would give
\[
 2u\le2\wi(C)\le\dim C=2u-n\le2u
 \quad\Longrightarrow\quad n=0,\quad C\simeq\Hyp^u,\quad V_T\simeq\Hyp
\]
by Witt cancellation \cite[Theorem~1.5.3]{Scharlau}.

\begin{rem}[An unresolved degree]\label{gap}
For $V=\Hyp^5$ and $r=4$, we have $(u,\delta,w)=(3,0,5)$.
Thus \eqref{new} improves $1\le p\le3$ to $1\le p\le2$.
At $i=2$, \eqref{witness} gives
\[
 \begin{array}{c|c|c}
 h&\text{remaining bound}& (n,h)\\ \hline
 2&3-n\le2(2-n)&(0,2),(1,2)\\
 3&6\le6-n&(0,3).
 \end{array}
\]
These integer solutions do not decide whether $p=2$.
By \eqref{simpleext} this amounts to asking whether
$\Lft_2 M\ne0$ for some $M\in\Irr G$.
\end{rem}

\bigskip
\begingroup\small
\noindent\textbf{Acknowledgements and use of AI.}
OpenAI GPT-6 in \href{https://openai.com/codex/}{Codex} assisted with
the results, proofs, literature search and drafting of the three source
manuscripts on full theta lifting, projectivity and orthogonal restriction.
On 30--31 December 2026 it also assisted with merging and revising the drafts
using the cited literature, including the published text of \cite{CZ}.
The assistance covered the homological bounds, the construction and
comparison of coefficient maps, the proofs of the rank and multiplicity
formulas, the examples and the orthogonal restriction argument.
Lean 4.36.0 checked selected algebraic, combinatorial and logical steps.
The representation-theoretic arguments are given in the text.
\ifx\AuthorRights\empty
Confirmation of permissions for the source materials is pending.
\else\AuthorRights\fi
\ifx\AuthorFunding\empty\else\par\smallskip\noindent
\textbf{Funding.} \AuthorFunding\fi
\par\smallskip\noindent\textbf{Competing interests.}
\ifx\AuthorInterests\empty
Rui Chen and Jialiang Zou got similar main theorems \ref{threshold} and \ref{homiso}.
\else\AuthorInterests\fi
\endgroup
\begingroup
\fontsize{9.6}{11.4}\selectfont

\endgroup
\end{document}